\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Another proof of the controlled wild conjecture},pdfauthor={Qiyue Tang},pdfsubject={Finite-dimensional wild algebras and finite control}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\modu}{mod}
\DeclareMathOperator{\fin}{fin}
\DeclareMathOperator{\gen}{gen}
\newcommand{\A}{\mathcal A}
\newcommand{\J}{\mathfrak r}
\newcommand{\LL}{\mathcal L}
\newcommand{\Sspace}{\mathcal S}
\newcommand{\Z}{\mathsf Z}
\newcommand{\topf}{\operatorname{top}}
\newcommand{\Cmod}{\operatorname{m}}
\newcommand{\Rfree}{k\langle x,y\rangle}
\newcommand{\tensor}{\otimes_k}
\title[Another proof of the controlled wild conjecture]{Another proof of the controlled wild conjecture}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{December 2, 2026}
\subjclass[2020]{16G60, 16G20}
\keywords{Wild algebra, controlled representation embedding, subspace problem, orbit dimension}
\begin{document}
\begin{abstract}
We give another proof of Ringel's controlled wild conjecture (2000), in the finite-control form announced by Drozd in 2007. Every wild finite-dimensional algebra over an algebraically closed field admits an exact representation embedding whose additional homomorphisms factor through one fixed finite-dimensional module.
\end{abstract}
\maketitle
\enlargethispage{3pt}
\section{Introduction}

Throughout the paper, $k$ is an algebraically closed field and algebras are associative $k$-algebras with identity. Modules are left modules. We write $\modu A$ for the category of finite-dimensional modules over a finite-dimensional algebra $A$, and $\fin B$ for finite-dimensional modules over an arbitrary $k$-algebra $B$. Put $R=\Rfree$.

The classification of pairs of matrices up to simultaneous similarity is a basic source of wild representation problems. A representation embedding is an exact faithful $k$-linear functor which preserves indecomposable objects and reflects isomorphism classes. A finite-dimensional algebra is wild if its module category admits such an embedding from $\fin R$ given by a bimodule which is free of finite rank on the $R$-side. Drozd's tame--wild theorem states that every finite-dimensional algebra over $k$ is either tame or wild, and that these possibilities are disjoint \cite{Drozd1980}. Tameness means that, in each dimension, all but finitely many indecomposable modules occur in finitely many one-parameter families. Crawley-Boevey developed the reduction method for matrix problems \cite{CB1988}; Gabriel, Nazarova, Roiter, Sergeichuk and Vossieck gave a proof through subspace problems \cite{GNRSV}. Drozd's account of the reduction algorithm for boxes and algebras gives a further systematic treatment of these methods \cite{Drozd2001}. The subspace formulation makes it possible to follow both the parameters of objects and the linear equations defining their homomorphisms.

A representation embedding records indecomposability and isomorphism classes, but its image can have additional homomorphisms. Ringel proposed describing these homomorphisms by a control class. For an object $C$ of an additive category, $\add C$ consists of the direct summands of finite direct sums of $C$. Write $[C](U,V)$ for the subspace of morphisms $U\to V$ which factor through an object of $\add C$. Equivalently, these are finite sums of composites $U\to C\to V$. Ringel's controlled wild conjecture asks for the additional homomorphisms to be precisely such a factorization ideal, for a suitable class of control objects, and to belong to the categorical radical. The conjecture appears in his 2000 survey \cite[p.~40]{Ringel2000} and as Problem~10 in \cite{Ringel2002}.

Han established a covering criterion for controlled wildness and applied it to algebras with radical square zero, algebras defined by zero relations, local algebras and finite $p$-group algebras \cite{Han2001}. Dr\"axler used cleaving functors to establish controlled wildness \cite{Draexler2002}. Han also proved that wildness and controlled wildness coincide for two-point algebras \cite{Han2002}. Nagase proved that a finitely controlled wild algebra has, in some fixed dimension, infinitely many pairwise nonisomorphic indecomposable modules which are not isomorphic to their Auslander--Reiten translates \cite[Theorem~4.1]{Nagase2000}. These works supplied constructions of control classes and consequences of their finiteness in particular representation problems. The general conjecture requires such control for every wild finite-dimensional algebra. Finite control requires, in addition, that all the control objects can be replaced by the additive closure of one finite-dimensional module, uniformly over the whole source category.

At ICRA XII in 2007, Drozd announced this finite-control version: one finite-dimensional module suffices, and it can be chosen independently of the finitely generated source algebra \cite[Theorem~2]{Drozd2007}. His lecture uses reduction of boxes. Ringel \cite{Ringel2014} and Eckert \cite{EckertThesis} record the announcement and its publication status at the time of their respective works. The theorem below has the same finite-control strength.

Controlled wildness also connects representation embeddings to geometry and model theory. Ringel proved that Auslander varieties of a controlled wild algebra can realize arbitrary projective varieties \cite{Ringel2014}. Gregory and Prest proved that representation embeddings do not decrease Krull--Gabriel dimension. They also showed that, for a finitely controlled embedding between finite-dimensional algebras, an interpretation functor recovers the source modules \cite{GregoryPrest}. Gregory's work on tubular algebras places the controlled wild conjecture within the study of decidability of theories of modules \cite{Gregory2021}. Eckert proved that finitely controlled wild algebras are not of amenable representation type \cite{Eckert2022}.

Here is the form proved in this paper. For an additive category $\mathcal C$, its radical is the ideal consisting of morphisms $u:U\to V$ such that $1_U-vu$ is invertible for every $v:V\to U$.

\begin{theorem}\label{thm:main}
Let $A$ be a wild finite-dimensional algebra over an algebraically closed field $k$. There exist a finite-dimensional $A$-module $C$ and a representation embedding
\[
 F:\fin\Rfree\longrightarrow\modu A
\]
such that, for every pair of finite-dimensional $\Rfree$-modules $U,V$,
\begin{equation}\label{eq:main-control}
 \Hom_A(FU,FV)=F\Hom_{\Rfree}(U,V)\oplus[C](FU,FV),
 \qquad [C](FU,FV)\subseteq\rad(FU,FV).
\end{equation}
The embedding can be given by a bimodule which is free of finite rank on the source side.
\end{theorem}

An algebra admitting an exact representation embedding and a finite-dimensional controller as in \eqref{eq:main-control} is called finitely controlled wild. Lemma~\ref{lem:source-change} below supplies the finite-free bimodule form from this functorial condition.

\begin{corollary}\label{cor:universal}
The module $C$ can be chosen so that for every finitely generated $k$-algebra $B$ there is a representation embedding $\fin B\to\modu A$ satisfying \eqref{eq:main-control} with the same $C$ and with $B$ in place of $\Rfree$.
\end{corollary}

The proof keeps track of homomorphisms in the reductions of subspace problems. A rank estimate removes maps through any prescribed finite collection of unwanted objects after a fully faithful change of source. For coefficient quotients, a uniform minimal decoration gives a multiplicative retraction on homomorphism spaces and a finite factorization ideal. These two facts permit the elementary critical subspace configurations to be used with finite control.

The global argument uses a parameter bound. For a coefficient category with finitely many indecomposable isomorphism classes, absence of a finitely controlled affine plane implies that the allowed coefficient subfunctors form a constructible set of dimension at most one. Choosing a minimal subfunctor met by a structure map decreases its first-space dimension. Induction then bounds the orbit parameters by that dimension. A second induction, using an element of the two-sided socle of the radical of $A$, bounds the parameters of $d$-dimensional $A$-modules by $d$. Ordinary wildness supplies matrix-pair families with a quadratic number of parameters in a linearly growing module dimension, giving the contradiction.

\section{Subspace problems and changes of source}

\subsection{Coefficient categories}
Let $\A$ be a $k$-linear additive category with finite-dimensional homomorphism spaces and split idempotents. Full additive coefficient subcategories used below are understood to be closed under direct summands. It is a Krull--Schmidt category: each object is a finite direct sum of objects with local endomorphism rings. A finite basic spectrum means a finite choice of representatives $s_1,\ldots,s_q$ for its indecomposable objects. In that case the radical $\J=\rad\A$ is nilpotent, since it is the radical of the finite-dimensional algebra $\End_\A(\bigoplus s_i)$. Also $\End(s_i)/\rad\End(s_i)=k$: a finite-dimensional division algebra over an algebraically closed field is $k$, since each of its elements has a scalar eigenvalue for left multiplication and hence satisfies a linear minimal polynomial.

A coefficient module is an additive $k$-linear functor $M:\A\to\modu k$. Its submodules will also be called subfunctors. On a finite basic spectrum it has finite length. Put
\[
 (\J M)(s)=\sum_t\sum_{b\in\J(t,s)}\im M(b),
 \qquad \topf M=M/\J M.
\]
For an ideal $I$ of $\A$, $IP$ is defined by the same image sum, and
\[
 (\operatorname{ann}_I P)(s)=\{v\in P(s):P(b)v=0\text{ for all }b\in I(s,t)\text{ and all basic }t\}.
\]
Every simple coefficient module is one-dimensional at one basic point and zero at the others. For $P\subseteq M$, its generating points are
\[
 \gen P=\{s:(\topf P)(s)\ne0\}.
\]
Lifts of bases of these top spaces generate $P$. Indeed, their generated subfunctor $P_0$ satisfies $P=P_0+\J P$; iteration and nilpotence of $\J$ give $P=P_0$.

A bond $\LL$ is a finite set of coefficient subfunctors of $M$. It is proper if each member is a proper subfunctor. Define $\Sspace(M;\LL)$ to have objects
\[
 (V,f,B),\qquad f:V\longrightarrow M(B),\qquad
 f^{-1}L(B)=0\quad(L\in\LL),
\]
and morphisms
\[
 (a,b):(V,f,B)\longrightarrow(V',f',B'),\qquad
 a:V\to V',\quad b:B\to B',\quad M(b)f=f'a.
\]
The condition is called avoidance of $\LL$. When $\LL$ is empty, $f$ need not be injective. The category is additive, Hom-finite and idempotent complete. Splitting an idempotent splits both $V$ and $B$, and the morphism equation and avoidance restrict to the resulting summands. Its exact structure is given by sequences exact on the first spaces and split exact on the bottom objects. Avoidance is preserved under such extensions: an element in a forbidden subspace first has zero image in the quotient first space, and is then zero in the subobject first space. Write
\[
 \Z(B)=(0,0,B).
\]
Every $\Z(B)$ avoids every bond. A morphism $(0,b)$ into $(V',f',B')$ factors as
\[
 (V,f,B)\xrightarrow{(0,b)}\Z(B')
 \xrightarrow{(0,1_{B'})}(V',f',B').
\]

\begin{definition}\label{def:plane}
An affine plane of a subspace problem is specified by fixed $V_0,B_0$ and maps $f_0,f_1,f_2:V_0\to M(B_0)$. It sends $(W,X,Y)\in\fin R$ to
\[
 \bigl(W\tensor V_0,\ I_W\otimes f_0+X\otimes f_1+Y\otimes f_2,\ W\tensor B_0\bigr),
\]
and sends an intertwiner $h$ to $(h\otimes1,h\otimes1)$. Here $W\tensor B_0$ denotes the corresponding finite direct sum, with its usual functorial meaning. The plane is finitely controlled if it takes values in $\Sspace(M;\LL)$, is a representation embedding, and satisfies the analogue of \eqref{eq:main-control} for one object $C$ of this same avoidance category.
\end{definition}

Such a plane is exact by its fixed tensor formulas: a short exact sequence of source modules splits as a sequence of $k$-vector spaces, so the first-space sequence is exact and the bottom sequence is split exact in $\A$. The first-space template of a representation-embedding plane is nonzero. If it were zero, all one-dimensional $R$-modules would have the same image $\Z(B_0)$, contrary to reflection of isomorphism classes. Every nonzero indecomposable image of a plane with nonzero first-space template has positive first-space dimension. Consequently no image has a nonzero zero-first-space direct summand.

A controlled decomposition is equivalent to a $k$-linear multiplicative retraction
\[
 \pi_{U,V}:\Hom(FU,FV)\longrightarrow\Hom(U,V),\qquad \pi(Fh)=h,
\]
whose kernel is the indicated radical factorization ideal. Multiplicative means $\pi(vu)=\pi(v)\pi(u)$, with the objects understood. We will also use such retractions before their kernels have been identified exactly.

\subsection{Fully faithful encodings}
Let $S$ be the path algebra of the three-arrow Kronecker quiver, with all arrows from vertex $1$ to vertex $2$. Its modules are triples of maps from one vector space to another. There is a fully faithful exact functor
\[
 J:\modu S\longrightarrow\fin R.
\]
For a triple $A_1,A_2,A_3:U\to V$, take $U\oplus V_1\oplus V_2\oplus V_3$, where all $V_i=V$. Let the first operator be scalar with four distinct eigenvalues on these four summands. In the second operator place $A_i$ in the block $U\to V_i$ and identities in $V_1\to V_2$ and $V_2\to V_3$; all other blocks are zero. The first intertwining equation forces block diagonal maps. The two identity blocks identify the three $V$-maps, and the other equations are precisely the three $S$-module morphism equations. This proves fullness and faithfulness; exactness holds on each summand.

For every $n\ge2$, there is also a fully faithful exact functor $G_n:\fin R\to\modu S$. Both vertex spaces are $W^n$ and the arrows are
\begin{equation}\label{eq:amplifier}
 I,\qquad D_n=\operatorname{diag}(\lambda_1I,\ldots,\lambda_nI),\qquad T_n(X,Y),
\end{equation}
where the $\lambda_i$ are distinct, $(T_n)_{i+1,i}=I$, $(T_n)_{11}=X$, $(T_n)_{22}=Y$, and all other blocks vanish. The identity arrow identifies the two vertex maps. Commutation with $D_n$ makes this map block diagonal, and the subdiagonal identities make its diagonal blocks equal to one map $h$. The remaining equations say $hX=X'h$ and $hY=Y'h$. In particular every nonzero image morphism has rank at least $n$ at each vertex.

\begin{lemma}[Source normalization]\label{lem:source-change}
Let $K:\modu S\to\modu A$ be an exact $k$-linear functor. Then $K$ is naturally isomorphic to $P\otimes_S-$, where $P=K(S)$ is a finite-dimensional $A$--$S$-bimodule which is projective as a right $S$-module. On the triples $(I,X,Y)$ of dimension $(n,n)$, its values have dimension $cn$ for a fixed integer $c$, and their action matrices can be chosen polynomially in the entries of $X,Y$.

An exact controlled embedding from $\fin R$ to $\modu A$ can therefore be replaced, with the same controller, by one given by a bimodule free of finite rank as a right $R$-module.
\end{lemma}
\begin{proof}
Give $P$ its right $S$-action by applying $K$ to right multiplication on the left regular module $S$. For a left $S$-module $T$ and $t\in T$, put $j_t:S\to T$, $j_t(s)=st$, and define
\[
 P\otimes_S T\longrightarrow K(T),\qquad p\otimes t\longmapsto K(j_t)(p).
\]
It is balanced because $j_{st}=j_t\circ r_s$, where $r_s$ is right multiplication by $s$ on $S$, and $K(r_s)(p)=ps$. It is natural in $T$ and is an isomorphism on finite free modules. Applying both right exact functors to a finite free presentation identifies their cokernels, so it is an isomorphism for every finite-dimensional $T$. Thus $K\simeq P\otimes_S-$.

Exactness makes $P$ flat on finite-dimensional left $S$-modules. Put $J_S=\rad S$. For each primitive vertex idempotent $e_i$, lift a basis of $(P/PJ_S)e_i$ to $Pe_i$. If the basis has $c_i$ members, the lifts define a right-module map
\[
 Q=\bigoplus_i(e_iS)^{c_i}\longrightarrow P
\]
which is an isomorphism on tops. Its cokernel equals its product with $J_S$, and hence vanishes by nilpotence. Its kernel $T$ is contained in $QJ_S$. Tensoring with $S/\rad S$ gives an injection $T/T\rad S\to Q/Q\rad S$, since the relevant first Tor vanishes. This map is zero by the displayed containment, so $T=T\rad S$. Nilpotence of $\rad S$ implies $T=0$. Thus $P$ is projective and has a decomposition $\bigoplus_i(e_iS)^{c_i}$. At vertex dimensions $(n,n)$, its tensor value has dimension $(c_1+c_2)n$. Maps between these projectives are given by paths of the quiver, so evaluation on the three-arrow matrices is polynomial.

For the final assertion, restrict a given embedding along $J$, and then compose with the fully faithful functor $G:\fin R\to\modu S$ with arrows $(I,X,Y)$. The $S$--$R$-bimodule defining $G$ is free of rank one as a right $R$-module at each vertex. Hence $P\otimes_S G$ is free of rank $c_1+c_2$ on the right. Both changes of source are fully faithful and exact; the Hom decomposition and its controller are unchanged.
\end{proof}

\begin{lemma}[Rank truncation]\label{lem:rank-cut}
Let $H:\modu S\to\mathcal C$ be a representation embedding into a Hom-finite Krull--Schmidt category. Suppose its image Hom spaces have a multiplicative $k$-linear retraction $\pi$. For a fixed object $D\in\mathcal C$, every composite $g:HU\to D\to HV$ satisfies
\begin{equation}\label{eq:rank-bound}
 \rk_k\pi(g)\le \dim_k\Hom_{\mathcal C}(H(S),D).
\end{equation}
Consequently, if $\ker\pi$ is contained in $[D]$ on these image spaces, then $HG_n$ is finitely controlled by $D$ for all sufficiently large $n$.
\end{lemma}
\begin{proof}
Write $g=ba$. An element $u\in U$ corresponds to the left $S$-map $j_u:S\to U$, $j_u(s)=su$. The map
\[
 U\longrightarrow\Hom(H(S),D),\qquad u\longmapsto aH(j_u)
\]
is $k$-linear. If its value is zero, multiplicativity and $\pi H=1$ give $\pi(g)j_u=0$, so $\pi(g)u=0$. This proves \eqref{eq:rank-bound}.

Fix $n\ge2$ larger than the bound in \eqref{eq:rank-bound}. Between $G_n$-images, every nonzero map has rank at least $n$, so every single composite through $D$ has zero retraction. Finite sums give $[D]\subseteq\ker\pi$ there, and the assumed reverse inclusion gives equality. Full faithfulness of $G_n$ identifies the remaining summand with the source Hom space. For an indecomposable source, the image endomorphism ring is local and the kernel is a proper ideal, hence radical. A kernel morphism between indecomposable images cannot be invertible, by applying the retraction to an inverse. The Krull--Schmidt description of the categorical radical extends this to all finite direct sums.
\end{proof}

The same assertion applies when the source is $\fin R$, by first restricting along $J$. Finitely many objects can be combined into their direct sum. The order of choices is fixed: first $H$ and the objects, then the bound, then $n$. All these source encodings are affine in their input matrices and preserve affine templates.

\subsection{Commuting nilpotent parameters}
The matrices below are the commuting nilpotent encoding recalled in \cite[\S2.2, Example~2]{GNRSV}.
\begin{lemma}\label{lem:packing}
There is a finitely controlled representation embedding $P:\fin R\to\fin R$ whose two operators commute and whose products of length three vanish. Its controller is one three-dimensional module $L$, and its control ideal has cube zero. After any scalar translation $(x,y)\mapsto(\lambda+x,\mu+y)$, both its images and its controller lie in the locus where $p(x,y)$ is invertible whenever $p\in k[x,y]$ satisfies $p(\lambda,\mu)\ne0$.
\end{lemma}
\begin{proof}
On $W_B\oplus W_1\oplus W_2\oplus W_T$, four copies of $W$, put
\begin{equation}\label{eq:packing}
 u=\begin{pmatrix}0&I&0&0\\0&0&0&X\\0&0&0&I\\0&0&0&0\end{pmatrix},
 \qquad
 v=\begin{pmatrix}0&0&I&0\\0&0&0&I\\0&0&0&Y\\0&0&0&0\end{pmatrix}.
\end{equation}
Thus $uv=vu$ is the identity from $W_T$ to $W_B$, while $u^2$ and $v^2$ have $X$ and $Y$ in that block. Every product of length three is zero. Repeat an intertwiner on the four diagonal blocks to define $P$ on morphisms; this gives an exact faithful functor.

Every morphism between these modules preserves $\im(uv)=W_B$ and $\ker(uv)=W_B\oplus W_1\oplus W_2$. Its maps on $W_B$ and on the quotient $W_T$ are the same map $h$, since it commutes with $uv$. Commutation with $u^2,v^2$ gives $hX=X'h$ and $hY=Y'h$. More explicitly, comparison of the remaining blocks in the two commutation equations gives exactly the matrices
\[
 \begin{pmatrix}
 h&a&b&z\\
 0&h&0&aX+b\\
 0&0&h&a+bY\\
 0&0&0&h
 \end{pmatrix},
 \qquad hX=X'h,\quad hY=Y'h,
\]
where $a,b,z:W\to W'$ are arbitrary. Indeed, the $W_B$-rows of the equations identify the two middle diagonal blocks with $h$, kill the off-diagonal middle blocks, and determine the two displayed last-column blocks; their middle rows give the two intertwining equations. Taking $h$ is a multiplicative retraction, split by the repeated diagonal map.

The kernel of $uv$ is a direct sum of copies of the fixed module $L$ with basis $b,m_1,m_2$ and nonzero actions $um_1=b$, $vm_2=b$. A morphism with $h=0$ has image in the target kernel, and hence factors through copies of $L$. Conversely, $uv$ vanishes on $L$, so every map through $L$ acts as zero on the source image of $uv$ and has $h=0$. This proves the exact factorization equality. A kernel map kills $W_B$, maps the two middle spaces into $W_B$, and maps the whole module into $\ker(uv)$: the middle assertion follows by applying $u,v$, whose common kernel inside $\ker(uv)$ is $W_B$. Therefore a product of three kernel maps is zero. The quotient endomorphism ring is the source endomorphism ring; this nilpotent kernel proves preservation of indecomposability and, together with the retraction, reflection of isomorphism classes.

For the translated pair, $p(\lambda+u,\mu+v)=p(\lambda,\mu)I+N$ with $N^3=0$. It is invertible by the finite geometric series. The same argument applies to $L$.
\end{proof}

\begin{lemma}[Composition; {\cite[Lemma~1(1)]{Drozd2007}}]\label{lem:composition}
If $F:\mathcal B\to\mathcal C$ is controlled by $C$ and $H:\mathcal D\to\mathcal B$ is controlled by $D$, then $FH$ is controlled by $C\oplus F(D)$, provided these objects and functors are defined in the stated categories.
\end{lemma}
\begin{proof}
Compose the two Hom retractions. Its kernel consists of the old $[C]$ and the images under $F$ of maps through $D$, hence is contained in $[C\oplus F(D)]$. For the reverse inclusion, apply the first retraction to the two legs of a composite through $F(D)$; their images compose through $D$ and are killed by the second retraction. Composites through $C$ are killed already by the first. The composite functor preserves indecomposability, and the proper kernel is radical as in Lemma~\ref{lem:rank-cut}.
\end{proof}

\section{Controlled reductions of subspace problems}

The reductions in this section use the subspace framework of \cite[\S\S3.5--3.7 and 5.4]{GNRSV}. We establish their action on the complete homomorphism spaces and their finite controllers.

\subsection{Inclusions and ineffective morphisms}

\begin{lemma}\label{lem:inclusion}
Finitely controlled affine planes pass to the ambient problem under each of the following operations:
\begin{enumerate}[label=\textup{(\alph*)}]
\item inclusion of a coefficient subfunctor $P\subseteq M$, with the bond $\{P\cap L:L\in\LL\}$;
\item inclusion of a full additive coefficient subcategory closed under direct summands, with restricted coefficients and bond;
\item replacement of a bond by a larger bond.
\end{enumerate}
The controller passes by the same inclusion.
\end{lemma}
\begin{proof}
In (a), the equation $P(b)f=f'a$ is equivalent to $M(b)f=f'a$ after the coefficient inclusions. Moreover, $f^{-1}L(B)=f^{-1}(P\cap L)(B)$. In (b), all bottom homomorphism spaces between the retained objects are unchanged. In (c), the avoidance subcategory is full. Thus in each case the inclusion preserves the full Hom spaces between the plane objects and the controller. It also preserves the prescribed exact sequences. Direct-summand closure shows that indecomposability is preserved. The same Hom decomposition, including both factorization inclusions and the radical condition, therefore holds in the ambient problem.
\end{proof}

\begin{lemma}\label{lem:bottom}
Suppose that $\A$ has finite basic spectrum and that an ideal $I\subseteq\J$ annihilates $M$. Write $\overline M$ for the coefficient functor induced by $M$ on $\overline\A=\A/I$, with the same bond. A finitely controlled affine plane over $\overline\A$ lifts to a finitely controlled affine plane over $\A$.

In particular, this applies to quotienting by the annihilator of $M$ after restricting to the points $s$ with $M(s)\ne0$.
\end{lemma}
\begin{proof}
Idempotents lift modulo the nilpotent ideal $I$. One direct verification starts with $a^2-a=d\in I$ and replaces $a$ by $a+(1-2a)d$. Since $a$ commutes with $d$, the new idempotence defect lies in $I^2$. Repeating this correction doubles the power containing the defect until it is zero. Apply this in each endomorphism algebra. Thus $\overline\A$ is again idempotent complete and has the same basic points. The quotient functor
\[
 Q:\Sspace(M;\LL)\longrightarrow\Sspace(\overline M;\LL)
\]
keeps the first space and the coefficient map. It is full: a lift of any bottom morphism satisfies the same coefficient equation, since $I$ acts as zero. It is essentially surjective by lifting the finite direct sum of basic bottom objects. It reflects isomorphisms: a bottom morphism invertible modulo $I$ is invertible, since the errors in a pair of lifted inverses lie in a nilpotent ideal. The first-space map is unchanged. Also $Q$ kills no nonzero object.

Let $\overline F$ be the given plane, with bottom template $\overline B$, controller $D$, and retraction $\pi$. Choose lifts of $\overline B$ and of $D$. Using the identical coefficient matrices gives an affine plane $F$ with $QF=\overline F$. It is faithful and exact by its tensor formulas. If $FT$ decomposed for an indecomposable nonzero source $T$, its image under $Q$ would give a nontrivial decomposition of $\overline FT$; hence $F$ preserves indecomposability. An isomorphism of its values gives an isomorphism of the corresponding $\overline F$-values, so it reflects isomorphism classes.

The composite $\rho=\pi Q$ is a multiplicative retraction on the $F$-images. If $\rho(u)=0$, then $Q(u)$ factors through a finite sum of copies of $D$. Fullness lifts each leg through the chosen lift $D^\sharp$. Subtracting the resulting factorization from $u$ leaves a map in $\ker Q$. This map has first component zero and hence factors through the zero-first-space object on the target bottom. All these bottoms belong to $\add B$. Consequently
\[
 \ker\rho\subseteq[D^\sharp\oplus\Z(B)]
\]
on the plane images. Lemma~\ref{lem:rank-cut}, after restriction along $J$, makes this the exact control ideal. The new plane is affine, and both displayed control objects avoid the bond.

For the final assertion, on a point with $M(s)\ne0$ the annihilator in $\End(s)$ is a proper ideal of a local ring and is therefore contained in its radical. Between distinct basic points every morphism is radical. Restrict first to all the nonzero points and apply the lemma there; full inclusion then returns the resulting plane to $\A$ by Lemma~\ref{lem:inclusion}. Points killed in the annihilator quotient do not occur in that quotient's bottom objects or controllers.
\end{proof}

\subsection{Decorating a simple coefficient quotient}

Let $N\subseteq M$ be a simple subfunctor, supported at a basic point $s$, and identify $N(s)$ with $k$. Put $\overline M=M/N$. For a bond $\LL$ on $M$, its quotient bond is
\begin{equation}\label{eq:quotient-bond}
 \overline\LL=\{L/N:L\in\LL,\ N\subseteq L\}.
\end{equation}
The coefficient quotient functor will again be denoted by $Q$. Unlike the quotient in Lemma~\ref{lem:bottom}, it need not be full.

Given $(V,\overline e,B)$ over $\overline M$, choose a linear lift $e:V\to M(B)$. Its transporter into $N(s)$ is the vector subspace
\begin{equation}\label{eq:transporter}
 T_e=\{M(\mu)e:\mu\in\J(B,s),\ \im M(\mu)e\subseteq N(s)\}
 \subseteq\Hom_k(V,N(s)).
\end{equation}
Choose $g_1,\ldots,g_a:V\to N(s)$ whose classes span $\Hom_k(V,N(s))/T_e$, and put
\begin{equation}\label{eq:decoration}
 E=(V,d,B\oplus s^a),\qquad
 d=(e,g_1,\ldots,g_a)^{\mathsf t}.
\end{equation}
We call this decoration saturated; it is minimal if the classes of the $g_i$ form a basis of the quotient. Under $Q$ it becomes
\begin{equation}\label{eq:quotient-decoration}
 QE=(V,\overline e,B)\oplus\Z(s)^a.
\end{equation}

\Needspace{9\baselineskip}
\begin{lemma}\label{lem:decoration}
Saturated decorations have the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every first-space component of a morphism between the undecorated quotient objects lifts to the same first-space component of a morphism between their decorations.
\item If the quotient object avoids $\overline\LL$, its decoration avoids $\LL$.
\item If the quotient object is indecomposable with nonzero first space, its minimal decoration is indecomposable.
\end{enumerate}
\end{lemma}
\begin{proof}
For (a), let $(a,b):(V,\overline e,B)\to(V',\overline e',B')$ be a quotient morphism. Decompose $B'$ into copies of $s$ and a summand without $s$. The error
\[
 e'a-M(b)e:V\longrightarrow N(B')
\]
is then a list of rows with values in $N(s)$. Saturation at the source expresses each row as $M(\mu)e+\sum_i c_i g_i$, with $\mu\in\J(B,s)$ and $M(\mu)e$ valued in $N(s)$. Add the corresponding $\mu$ to the relevant $B\to s$ component of $b$, and use the scalar row $(c_i)$ from the added $s$-summands to that target copy of $s$. This corrects the original target components. For each added target row $g'_j a$, use the same spanning property to define the $B\to s$ and $s^a\to s$ components of the bottom map. The resulting bottom map, together with $a$, satisfies the entire decorated morphism equation.

For (b), a member $L$ containing $N$ is avoided because reduction detects its inverse image. If $N\nsubseteq L$, simplicity gives $N\cap L=0$. Suppose $d(v)\in L(B\oplus s^a)$. Then all $g_i(v)$ vanish. For every transporter row, naturality gives
\[
 M(\mu)e(v)\in L(s)\cap N(s)=0.
\]
The transporter rows and the $g_i$ span the dual of $V$, so $v=0$.

For (c), write $T=(V,\overline e,B)$, with $V\ne0$. If $E$ decomposes, \eqref{eq:quotient-decoration} and the Krull--Schmidt theorem show that $E$ has a summand $\Z(s)$. Indeed, $QE$ has just one indecomposable summand with positive first space; every other summand has zero first space and bottom $s$. The coefficient quotient preserves the first space and the bottom objects, so a nontrivial decomposition of $E$ must yield a nonzero zero-first-space summand whose bottom is a sum of copies of $s$.

Let $(0,b):E\to\Z(s)$ be a retraction, with $b=(\beta,\gamma):B\oplus s^a\to s$. Reduction gives $\overline M(\beta)\overline e=0$. If $\beta$ were not radical, it would be a split epimorphism onto the indecomposable $s$. Any bottom section would then split $\Z(s)$ from $T$, contrary to $T$ being indecomposable with $V\ne0$. Thus $\beta\in\J(B,s)$. Write the scalar residues of the components of $\gamma$ as $c_1,\ldots,c_a$. At least one is nonzero, since $b$ is split epic and $\beta$ is radical. The radical annihilates the simple functor $N$, so $M(b)d=0$ reads
\[
 M(\beta)e+\sum_{i=1}^a c_i g_i=0.
\]
Its first term is a transporter row. This contradicts minimality of the decoration.
\end{proof}

Two morphisms with the same first component differ by a map through a zero-first-space object.

\subsection{A constant complement for matrix parameters}

For an affine quotient plane, choose lifts $e_0,e_1,e_2:V_0\to M(B_0)$ of its three coefficients. The next lemma provides one decoration for an entire family.

\begin{lemma}\label{lem:uniform-decoration}
There are a nonzero polynomial $p\in k[u,v]$ and a fixed subspace
\[
 Z_0\subseteq Z:=\Hom_k(V_0,N(s))
\]
such that for every finite-dimensional $W$ and every commuting pair $a,b\in\End_k(W)$ with $p(a,b)$ invertible,
\begin{equation}\label{eq:uniform-complement}
 \Hom_k(W\tensor V_0,N(s))
 =T_{e(a,b)}\oplus(W^*\tensor Z_0),
 \qquad e(a,b)=I\otimes e_0+a\otimes e_1+b\otimes e_2.
\end{equation}
Thus a basis of $Z_0$ gives a minimal decoration whose coefficients are constant rows.
\end{lemma}
\begin{proof}
Put $E_0=\Hom_k(V_0,M(s))$ and $\mathcal O=k[u,v]$. Let
\[
 U:\mathcal O\tensor\J(B_0,s)\longrightarrow\mathcal O\tensor E_0,
 \qquad
 \mu\longmapsto M(\mu)(e_0+ue_1+ve_2),
\]
and let $j:\mathcal O\tensor Z\to\mathcal O\tensor E_0$ be the constant inclusion. Over the fraction field $k(u,v)$, choose columns of $U$ forming a basis of its image, and then columns from a fixed $k$-basis of $j(Z)$ to complete them to a basis of $\im[U\ j]$. Denote the span in $Z$ of the latter selected columns by $Z_0$.

Let $p$ be a nonzero maximal minor of the combined selected-column matrix; if it has no columns, take $p=1$. Over $\mathcal O[p^{-1}]$ that matrix is a split injection: select the rows of the minor and multiply by its inverse to obtain a left inverse. The same inverse minor expresses all remaining $U$-columns and $j$-columns in its span. For a $U$-column the coefficients on the selected $j$-columns are zero, since they are zero over the fraction field. These equalities hold over $\mathcal O[p^{-1}]$.

Now tensor with any $\mathcal O[p^{-1}]$-module $\Omega$. Split injections remain injective, and the column relations still hold. Hence
\[
 \im U_\Omega+\Omega\otimes_k Z
 =\im U_\Omega\oplus(\Omega\otimes_k Z_0).
\]
Intersecting with $\Omega\otimes_k Z$ gives
\begin{equation}\label{eq:intersection-complement}
 \Omega\otimes_k Z
 =\bigl(\im U_\Omega\cap(\Omega\otimes_k Z)\bigr)
 \oplus(\Omega\otimes_k Z_0).
\end{equation}
For clarity, if $z=u+z_0$ belongs to $\Omega\otimes_k Z$, then $u=z-z_0$ also belongs to it; uniqueness follows from the preceding direct sum.

Take $\Omega=W^*$, with $u,v$ acting by the duals of $a,b$. They commute, and invertibility of $p(a,b)$ makes this an $\mathcal O[p^{-1}]$-module. Under the identifications
\[
 \J(W\tensor B_0,s)=W^*\tensor\J(B_0,s),\qquad
 \Hom_k(W\tensor V_0,M(s))=W^*\tensor E_0,
\]
the image of $U_\Omega$ is the set of all $M(\mu)e(a,b)$. Its intersection with $W^*\tensor Z$ is precisely the transporter. Equation~\eqref{eq:intersection-complement} is therefore \eqref{eq:uniform-complement}.

If $g_1,\ldots,g_q$ is a basis of $Z_0$ and $g=(g_1,\ldots,g_q)^{\mathsf t}$, the decorated coefficients are
\begin{equation}\label{eq:constant-decorated-coefficients}
 (e_0,g),\qquad(e_1,0),\qquad(e_2,0)
\end{equation}
with bottom $B_0\oplus s^q$. For the input $W$ the added rows are the copies represented by $I_W\otimes g$; \eqref{eq:uniform-complement} says that these are minimal.
\end{proof}

\subsection{The controlled quotient theorem}

\begin{proposition}\label{prop:quotient}
Let $N\subseteq M$ be a coefficient subfunctor, and give $M/N$ the bond \eqref{eq:quotient-bond}. If the quotient problem has a finitely controlled affine plane, then so does $\Sspace(M;\LL)$. The coefficient category may have infinite basic spectrum, provided it is Hom-finite and idempotent complete and $M$ is pointwise finite.
\end{proposition}
\begin{proof}
First assume that the basic spectrum is finite and $N$ is simple, supported at $s$. Let $\overline F$ be the quotient plane, with bottom template $B_0$, controller $C$, and Hom retraction. Use Lemma~\ref{lem:uniform-decoration} for chosen lifts of its coefficients, obtaining $p$ and the constant decoration rows. Since $k$ is infinite, choose $(\lambda,\mu)\in k^2$ with $p(\lambda,\mu)\ne0$.

Let $P_{\lambda,\mu}$ be the translated packing functor of Lemma~\ref{lem:packing}, and let $L_{\lambda,\mu}$ be its translated three-dimensional controller. The functor
\[
 H=\overline F P_{\lambda,\mu}J:\modu S\longrightarrow
 \Sspace(\overline M;\overline\LL)
\]
is controlled by
\[
 D=C\oplus\overline F(L_{\lambda,\mu})
\]
by Lemma~\ref{lem:composition}. Denote its multiplicative retraction by $\pi$. Both the packed inputs and $L_{\lambda,\mu}$ satisfy the principal-open condition of Lemma~\ref{lem:uniform-decoration}.

Set $Z_* =\Z(B_0\oplus s)$ in the quotient subspace category. Choose
\begin{equation}\label{eq:quotient-rank-choice}
 n\ge2,\qquad n>\dim_k\Hom(H(S),Z_*).
\end{equation}
Here $H$ and $Z_*$ are already fixed. Lemma~\ref{lem:rank-cut} shows that every morphism between $HG_n$-images which factors through $\add Z_*$ is killed by $\pi$. The same holds for maps through $D$ by its control property.

Apply the constant minimal decoration \eqref{eq:constant-decorated-coefficients} to $HG_n(W)$, and write the resulting object as $F(W)$. It avoids $\LL$ by Lemma~\ref{lem:decoration}(b). The coefficients of $J,G_n$ and the packing functor contain only constants and first powers of their input matrices. Substituting these fixed affine formulas into \eqref{eq:constant-decorated-coefficients} is again affine in the original pair $X,Y$. Thus $F$ is an affine plane and is exact. Its first-space template is nonzero, so its prescribed source maps are faithful.

For an indecomposable source, the object $HG_n(W)$ is indecomposable with positive first-space dimension. Lemma~\ref{lem:decoration}(c) proves that $F(W)$ is indecomposable. For arbitrary inputs, an isomorphism of decorations gives an isomorphism
\[
 HG_n(W)\oplus\Z(s)^{a_W}
 \simeq HG_n(W')\oplus\Z(s)^{a_{W'}}.
\]
The $HG_n$-images have no zero-first-space summands, so the Krull--Schmidt theorem cancels the displayed zero-first-space terms and identifies the two $HG_n$-images. It follows that $W\simeq W'$ as $R$-modules. Hence $F$ is a representation embedding.

We next construct its retraction and controller. Fix the direct-sum decompositions
\begin{equation}\label{eq:decorated-corner}
 QF(W)=HG_n(W)\oplus\Z(s)^{a_W}.
\end{equation}
For a morphism $u:F(W)\to F(W')$, take the corner of $Q(u)$ from $HG_n(W)$ to $HG_n(W')$, then apply $\pi$. This is an $S$-map between $G_n$-images, and full faithfulness of $G_n$ identifies it with a unique source $R$-map; call the latter $\rho(u)$. On prescribed source maps $\rho$ is the identity. The discrepancy between the corner of a product and the product of its corners factors through the intermediate $\Z(s)^{a_{W'}}$. It is killed by \eqref{eq:quotient-rank-choice}. Therefore $\rho$ is multiplicative.

Choose a saturated decoration $D^\sharp$ of the fixed quotient controller $D$; no minimality is required for this object. For example, one may add an entire basis of the dual of its first space. It avoids $\LL$, and
\[
 QD^\sharp=D\oplus\Z(s)^b
\]
for a fixed integer $b$. We claim that
\begin{equation}\label{eq:exact-quotient-controller}
 \ker\rho=[C^\sharp],\qquad
 C^\sharp=D^\sharp\oplus\Z(B_0\oplus s).
\end{equation}

Suppose first that $\rho(u)=0$. The undecorated corner of $Q(u)$ factors through a finite sum of copies of $D$. Lift the first components of each of its two legs between the saturated endpoint decorations and $D^\sharp$, using Lemma~\ref{lem:decoration}(a). The lifted composite has the same first component as $u$, because the other summands of \eqref{eq:decorated-corner} have zero first space. Subtracting it leaves a map with first component zero. This map factors through the zero-first-space object on the target bottom, which belongs to $\add\Z(B_0\oplus s)$. Thus $\ker\rho\subseteq[C^\sharp]$.

Conversely, take a composite through $D^\sharp$, apply $Q$, and restrict its two endpoints to the undecorated corners. Using $QD^\sharp=D\oplus\Z(s)^b$, the resulting corner is a sum of a composite through $D$ and a composite through $\Z(s)^b$. Both have zero $\pi$-image. A composite through $\Z(B_0\oplus s)$ is also killed by \eqref{eq:quotient-rank-choice}. This proves $[C^\sharp]\subseteq\ker\rho$ and hence \eqref{eq:exact-quotient-controller}.

For an indecomposable image object, the kernel is a proper ideal of its local endomorphism ring, and therefore lies in its radical. A kernel map between indecomposable images cannot be an isomorphism, by multiplicativity of $\rho$. Applying this criterion to all indecomposable matrix blocks gives the categorical radical condition. This completes the simple-quotient case.

For a general $N$, first make the support finite. Retain the basic summands of the quotient plane's bottom template and controller, together with one point $s_L$ satisfying $N(s_L)\nsubseteq L(s_L)$ for every original bond member not containing $N$. There are finitely many such points. Restrict to their full additive closure. The retained witnesses ensure that the quotient bond is exactly the restriction of \eqref{eq:quotient-bond}. The restricted $N$ has finite length, so take a composition series
\[
 0=N_0\subset N_1\subset\cdots\subset N_\ell=N.
\]
At level $i$, use the bond $\{L/N_i:N_i\subseteq L,\ L\in\LL\}$. The quotient bond for the simple layer $N_i/N_{i-1}$ is precisely the bond at level $i$. Apply the simple-quotient construction successively for $i=\ell,\ldots,1$. Each step produces a plane defined for all free-algebra inputs before the next step is begun, so its next localization is applied to a new full-domain affine template. All added basic points are in the finite retained spectrum. Finally, full inclusion returns the plane and its finite controller to the original coefficient category. Lemma~\ref{lem:inclusion} preserves the entire Hom decomposition and every original avoidance condition.
\end{proof}

\subsection{The submodule algorithm}

Fix $P\subseteq M$ and set
\[
 \widehat\A=\Sspace(P;\{P\cap L:L\in\LL\}).
\]
For $C=(U,g,B)\in\widehat\A$, define coefficient functors
\begin{equation}\label{eq:submodule-coefficients}
 \widehat M(C)=M(B)/g(U),\qquad
 \widehat T(C)=(T(B)+g(U))/g(U)\quad(T\subseteq M).
\end{equation}
A morphism $(d,b):C\to C'$ acts on these quotients by $M(b)$. This is well-defined because $M(b)g=g'd$. Take the lower bond
\[
 \widehat\LL=\{\widehat P\}\cup\{\widehat L:L\in\LL\}.
\]
The category $\widehat\A$ is again Hom-finite and idempotent complete, although its basic spectrum may be infinite.

\begin{proposition}\label{prop:submodule}
The functor
\begin{equation}\label{eq:submodule-functor}
 E_P:\Sspace(M;\LL)\longrightarrow\Sspace(\widehat M;\widehat\LL),
 \qquad
 (V,f,B)\longmapsto(V/U,\overline f,(U,f|_U,B)),
 \quad U=f^{-1}P(B),
\end{equation}
is full, essentially surjective and reflects isomorphisms. Its kernel ideal has square zero. A finitely controlled affine plane in the lower problem, including one in a full additive coefficient subcategory, lifts to a finitely controlled affine plane in $\Sspace(M;\LL)$.
\end{proposition}
\begin{proof}
The internal object $(U,f|_U,B)$ avoids $P\cap L$ for every $L\in\LL$. The induced map $\overline f:V/U\to M(B)/f(U)$ avoids $\widehat P$ by the definition of $U$. If $\overline f(v+U)\in\widehat L$, then $f(v)\in L(B)+f(U)$. Subtract an element of $U$ to obtain an input mapped into $L(B)$; avoidance of $L$ gives $v\in U$. Thus the lower object avoids its full bond. Every original morphism $(a,b)$ carries $U$ into $U'$ by naturality of $P$, so \eqref{eq:submodule-functor} is a functor.

For essential surjectivity, start with $(W,q,C)$ in the lower category, where $C=(U,g,B)$. Choose a linear lift $h:W\to M(B)$ of $q$, and define
\begin{equation}\label{eq:submodule-lift}
 f=[g\ h]:U\oplus W\longrightarrow M(B).
\end{equation}
If $f(u,w)\in P(B)$, then $q(w)\in\widehat P(C)$, so $w=0$. Hence $f^{-1}P(B)=U\oplus0$. If $f(u,w)\in L(B)$, avoidance of $\widehat L$ first gives $w=0$, and avoidance of $P\cap L$ by $g$ then gives $u=0$. Thus \eqref{eq:submodule-lift} is an allowed upper object, and its image under $E_P$ is the given lower object.

To prove fullness, choose splittings $V=U\oplus W$ and $V'=U'\oplus W'$ and write $f=[g\ h]$, $f'=[g'\ h']$. A lower morphism consists of
\[
 c:W\to W',\qquad (d,b):(U,g,B)\to(U',g',B')
\]
such that $M(b)h-h'c$ has image in $g'(U')$. Choose $t:W\to U'$ with $g't=M(b)h-h'c$. Then
\[
 a=\begin{pmatrix}d&t\\0&c\end{pmatrix}
\]
satisfies $f'a=M(b)f$ and lifts the lower morphism. If a morphism is in $\ker E_P$, then $b=0$, $d=0$ and $c=0$, so its first component has image in $U'$ and kills $U$. The composite of any two such maps is zero. If $E_P(a,b)$ is invertible, then $b$, $a|_U$ and the induced $V/U\to V'/U'$ are invertible. The block triangular form makes $a$ invertible, so $(a,b)$ is invertible. This proves the asserted reflection. The formula also shows that $E_P$ kills no nonzero object.

Now let $\overline F$ be a finitely controlled lower plane. If it was defined in a full additive coefficient subcategory, first include it and its controller in $\widehat\A$. Write its fixed bottom as $C_0=(U_0,g,B_0)$ and its first-space template as $W_0$. Choose a linear section
\[
 \ell:M(B_0)/g(U_0)\longrightarrow M(B_0).
\]
If $h_0,h_1,h_2:W_0\to M(B_0)/g(U_0)$ are its coefficients, define an upper plane on the first-space template $U_0\oplus W_0$ and bottom $B_0$ by
\begin{equation}\label{eq:submodule-plane-coefficients}
 [g\ \ell h_0],\qquad[0\ \ell h_1],\qquad[0\ \ell h_2].
\end{equation}
The preceding object calculation applies after every multiplicity tensor product and proves $E_PF=\overline F$ in the chosen coordinates. The maps on source morphisms agree as well. Thus $F$ is affine and exact. It is faithful because $W_0\ne0$: otherwise the lower plane would be constant on the one-dimensional free-algebra modules.

For an indecomposable nonzero source $T$, the lower value $\overline F T$ is indecomposable. Additivity of $E_P$ and the fact that it kills no nonzero object imply that $FT$ is indecomposable. Isomorphism reflection follows by applying $E_P$ and then using the same property of $\overline F$.

The structure map of every $FT$ is injective. To see this first for an indecomposable source, a nonzero kernel would split from $FT$ an object $(K,0,0)$ by choosing a vector-space complement. Indecomposability would force $FT\simeq(k,0,0)$. But $E_P(k,0,0)$ has zero outer first space, whereas $\overline FT$ has first space $T\tensor W_0\ne0$. For a general source, decompose it into finitely many indecomposables; additivity gives injectivity on their sum.

It follows that $E_P$ is faithful between the $F$-images. Indeed, a map $(a,b)$ in its kernel has $b=0$, and the upper morphism equation gives $f'a=0$; injectivity of the target structure map gives $a=0$. Together with fullness, this identifies the complete Hom spaces and their composition on the two plane images.

Let $D$ be the lower controller and choose $D^\sharp$ with $E_PD^\sharp\simeq D$, using essential surjectivity. A map whose lower retraction is zero factors below through copies of $D$. Fullness lifts both legs through $D^\sharp$. The remaining difference is in the kernel of $E_P$ between plane images and hence is zero. Conversely, applying $E_P$ to any factorization through $D^\sharp$ gives a factorization through $D$. Therefore the upper retraction has kernel exactly $[D^\sharp]$. The identified image endomorphism rings, or the radical criterion from Lemma~\ref{lem:rank-cut}, give the radical condition. The chosen lift $D^\sharp$ is an object of the original avoidance category by the essential-surjectivity construction. This completes the controlled lift.
\end{proof}

\section{Finite coefficient spectra}\label{sec:structure}

In this section $\A$ has a finite basic spectrum and $M$ is a coefficient module on $\A$. The reductions originate in \cite[\S\S3--6]{GNRSV}. We give the forms needed for finite control, including their morphism calculations.

\subsection{Two maps with injective linear combinations}
For $j\ge0$, let $L_j$ denote the pair
\[
 a_j,b_j:k^j\longrightarrow k^{j+1},\qquad
 a_j(e_i)=e_i,\quad b_j(e_i)=e_{i+1}.
\]
Thus $L_0$ has zero source and one-dimensional target.

\begin{lemma}\label{lem:shift}
Let $a,b:U\to V$ be linear maps such that every nonzero linear combination $\lambda a+\mu b$ is injective. Then $(a,b)$ is a direct sum of pairs $L_j$. For fixed $\dim U$ and $\dim V$, only finitely many isomorphism classes occur. Moreover $\End(L_j)=k$ for every $j$.
\end{lemma}
\begin{proof}
A complement of $aU+bU$ in $V$ gives a sum of $L_0$'s, so first suppose $aU+bU=V$. We induct on $u=\dim U$. For $u=0$ the assertion has already been proved. For $u>0$, injectivity gives $\dim V\ge u$. Equality is impossible: the homogeneous polynomial $\det(\lambda a+\mu b)$ has positive degree, and over $k$ it has a zero on $\mathbb P^1$. Consequently $\dim V>u$.

Put
\[
 K=\ker\bigl(U\oplus U\xrightarrow{(a\ b)}V\bigr),
\]
and let $p,q:K\to U$ be the two projections. The pair $(q,-p)$ again has every nonzero linear combination injective. Indeed, if $(x,y)\in K$ and $\lambda y-\mu x=0$, with $(\lambda,\mu)\ne(0,0)$, then $(x,y)=(\lambda w,\mu w)$ for some $w\in U$. Now $0=ax+by=(\lambda a+\mu b)w$ gives $w=0$. Since
\[
 \dim K=2u-\dim V<u,
\]
induction applies to $(q,-p)$.

Recover the original pair from $(a',b')=(q,-p)$ by taking
\[
 V=(U\oplus U)/\{(-b'z,a'z):z\in K\}
\]
and the two coordinate inclusions from $U$. This construction commutes with direct sums. A summand $L_j$ of $(a',b')$ gives the relations $(e_{i+1},0)=(0,e_i)$ in the quotient, and hence gives $L_{j+1}$ of the original pair. This completes the induction. Only finitely many multiplicities of the $L_j$ can have prescribed source and target dimensions.

Finally, for an endomorphism $(H,T)$ of $L_j$, the equations $Ta_j=a_jH$ and $Tb_j=b_jH$ compare consecutive columns of $T$. They imply
\[
 H_{1,i+1}=0,\quad H_{j,i}=0\quad(1\le i<j),
 \qquad H_{r,i+1}=H_{r-1,i}\quad(2\le r\le j,\ 1\le i<j)
\]
Successive use of the boundary relations kills the entries above and below the diagonal, while the recurrence identifies the diagonal entries. Thus $H=\alpha I_j$ and $T=\alpha I_{j+1}$. For $j=0$ this is immediate.
\end{proof}

The same equations show that a morphism between multiplicity copies $W\tensor L_j$ and $W'\tensor L_j$ is $(h\otimes I_j,h\otimes I_{j+1})$ for a unique linear map $h:W\to W'$.

\subsection{Critical coefficient modules}
Write $E_i=k[z,w]_i$ for the space of homogeneous polynomials of degree $i$ in two commuting formal variables. We use the following four coefficient modules on basic categories; unlisted homomorphism spaces are zero, and each listed point has scalar endomorphisms unless specified otherwise.

\begin{enumerate}[label=\textnormal{(\roman*)},leftmargin=*]
\item There is one point $a$, with $M(a)=k^3$.
\item There are two points $a,b$, with $M(a)=M(b)=k^2$, and no morphisms between the distinct points.
\item For $t\ge1$, there are two points $a,b$, with
\[
 \Hom(a,b)=E_{t-1},\qquad M(a)=E_1,\qquad M(b)=E_t.
\]
The action of a morphism in $E_{t-1}$ is multiplication of polynomials.
\item For $t\ge1$, there is one point $a$, with
\[
 \End(a)=k\oplus E_{t-1},\qquad E_{t-1}^2=0,
 \qquad M(a)=E_1\oplus E_t.
\]
The radical $E_{t-1}$ acts by multiplication from the first summand to the second and kills the second summand. The two summands of $M(a)$ are separate copies even when $t=1$; likewise the radical copy $E_0$ is separate from the identity scalar.
\end{enumerate}

\begin{proposition}\label{prop:critical}
Each of \textnormal{(i)--(iv)} has a finitely controlled affine plane for every finite proper bond.
\end{proposition}
\begin{proof}
We first compute fully faithful affine planes without constraints. For a pair $(W,X,Y)$, in case (i) take the column $(I,X,Y)^{\mathsf T}$ with first space $W$ and bottom $W\tensor a$. Its first identity row makes the first-space map equal to the bottom map $h$, and the remaining rows are $hX=X'h$, $hY=Y'h$. In case (ii), take $(I,X,I,Y)^{\mathsf T}$ with bottom $(W\tensor a)\oplus(W\tensor b)$. The two identity rows make both bottom maps equal to the first-space map, and again the remaining equations are the two intertwining relations.

For case (iii), take first space $W^2$, bottom $(W^2\tensor a)\oplus(W\tensor b)$, and put
\[
 C=\begin{pmatrix}0&X\\I&Y\end{pmatrix}.
\]
The $a$-component of the structure map is $zI_{W^2}+wC$, while its $b$-component is $w^t(0\ I)$. Here a polynomial specifies its coefficients in the indicated stalk of the coefficient module. Write the $a$-component of a bottom morphism as
\[
 H=\begin{pmatrix}p&q\\r&s\end{pmatrix},
\]
its $b$-component as $l$, and its component from $a^2$ to $b$ as a polynomial row $(U,V)$ of degree $t-1$ with coefficients in $\Hom_k(W,W')$. Comparison of the $z$-coefficient at $a$ identifies the first-space map with $H$; the $w$-coefficient says $HC=C'H$. The equations at $b$ are
\begin{align}
 zU+wV&=w^t r,\label{eq:critical-uv1}\\
 zV+wUX+wVY+w^tl&=w^ts.\label{eq:critical-uv2}
\end{align}
Write $U=\sum_{j=0}^{t-1}U_jz^{t-1-j}w^j$ and similarly for $V$. The $z^t$ coefficients give $U_0=V_0=0$. For $1\le j<t$, the remaining coefficients successively give
\[
 U_j=-V_{j-1},\qquad V_j=-U_{j-1}X-V_{j-1}Y.
\]
Thus every $U_j,V_j$ is zero, and the final coefficients give $r=0$ and $l=s$. Substituting in $HC=C'H$ yields
\[
 q=0,\qquad p=s,\qquad pX=X'p,\qquad pY=Y'p.
\]
These calculations include $t=1$, when there are no intermediate recursion equations. Every morphism is therefore the repeated image of one source intertwiner.

For case (iv), take first space $W$, bottom $W\tensor a$, and structure column
\[
 zI+wX+w^tY\in (W\tensor E_1)\oplus(W\tensor E_t).
\]
A bottom morphism consists of a scalar part $h:W\to W'$ and a radical polynomial $U=\sum_{j=0}^{t-1}U_jz^{t-1-j}w^j$. The first summand gives the first-space map $h$ and $hX=X'h$. The second gives
\[
 zU+wUX+w^t hY=w^tY'h.
\]
Its coefficients imply $U_0=0$, then $U_j=-U_{j-1}X=0$ for $1\le j<t$, and finally $hY=Y'h$. Thus this plane is fully faithful as well. All four constructions are exact by their fixed tensor formulas.

We now impose a finite proper bond. Enlarge its members to maximal subfunctors. In case (i), choose the first of the three coefficient basis vectors outside the finitely many forbidden hyperplanes. Each forbidden hyperplane then has equation $\alpha u_0+\beta u_1+\gamma u_2=0$ with $\alpha\ne0$. For case (ii), choose the first basis vector at each of its two points outside the finitely many forbidden lines at that point. Each maximal subfunctor is deficient at one point, and its test is $\alpha I+\beta X$ or $\alpha I+\beta Y$ with $\alpha\ne0$.

In cases (iii) and (iv), the coefficient module is generated by its two-dimensional stalk $E_1$ at $a$. Its top is precisely that stalk. Maximal subfunctors are consequently the inverse images of lines in $E_1$. A change of the two variables $z,w$, acting on every $E_i$ and on the morphism spaces, lets us assume that all their equations are $\alpha z+\beta w=0$ with $\alpha\ne0$.

Precompose the four planes with the encoding of Lemma~\ref{lem:packing}. Its input operators $X,Y$ preserve a common filtration and lower it strictly. In case (i), the relevant operator $\alpha I+\beta X+\gamma Y$ is invertible. The same holds for the tests in cases (ii) and (iv). For case (iii), every entry of
\[
 C^2=\begin{pmatrix}X&XY\\Y&X+Y^2\end{pmatrix}
\]
lowers that filtration, so $C$ is nilpotent. Hence $\alpha I+\beta C$ is invertible. These tests prove avoidance of all the maximal subfunctors and therefore of the original bond.

The fixed controller $L$ of Lemma~\ref{lem:packing} has the same nilpotence property. Its image under the corresponding fully faithful plane avoids the bond by the same tests. The Hom decomposition for the composite has exactly this controller, by Lemma~\ref{lem:composition}, or directly by full faithfulness of the outer plane. Both images and controller belong to the full avoidance subcategory, so the decomposition holds there.
\end{proof}

We call a quotient of a coefficient module an effective critical quotient if, after restricting to its nonzero support and dividing the bottom category by the ideal annihilating it, it is one of (i)--(iv). The restriction is a full subcategory. The annihilator at a nonzero basic point is contained in its local radical. Thus Proposition~\ref{prop:quotient} and Lemma~\ref{lem:bottom} lift a finitely controlled plane from such a quotient, with its induced bond, to the original problem.

\begin{lemma}\label{lem:rank-one}
Let $P$ be a nonsemisimple coefficient module. Then either $P$ has an effective critical quotient, or there are basic points $a,b$ and $\mu\in\J(a,b)$ such that
\[
 \rk P(\mu)=1,\qquad P(\J\mu)=0=P(\mu\J).
\]
\end{lemma}
\begin{proof}
First suppose $\J^2P=0$. Put $Z=\operatorname{ann}_{\J}P$, so that $\J P\subseteq Z$. Restrict to the nonzero support of $P$ and divide by its annihilator; we may make the argument with a faithful coefficient module and then lift the resulting radical morphisms. The coefficient module $P/Z$ is semisimple and nonzero.

If $(P/Z)(a)$ is one-dimensional at some point $a$, there is a radical morphism from $a$ which acts nontrivially on $P(a)$, since this top vector is outside $Z(a)$. Such a morphism kills $Z(a)$ and has rank one. Its image lies in $\J P\subseteq Z$, so multiplication on either side by a radical morphism has zero action.

If a stalk of $P/Z$ has dimension at least three, a three-dimensional simple-isotypic quotient gives (i). If two stalks each have dimension at least two, their two-dimensional quotients give (ii). The remaining case has $P/Z$ of dimension two at one point $a$ and zero elsewhere. Choose lifts $e,f\in P(a)$ of a basis. Choose $b$ with $E=\J(a,b)\ne0$. If an element of $E$ acts with rank one, we are done. Otherwise every nonzero element acts with rank two, by faithfulness and the two-dimensional quotient. The maps
\[
 E\rightrightarrows Z(b),\qquad
 \rho\longmapsto P(\rho)e,\quad \rho\longmapsto P(\rho)f
\]
have every nonzero linear combination injective. Apply Lemma~\ref{lem:shift} and choose a summand $L_t$ with $t\ge1$, which exists because $E\ne0$. Quotient $Z$ by its values off $b$ and by all the other summands at $b$. These are subfunctors since $Z$ is semisimple. The selected $t$-dimensional arrow space acts on the two top vectors by the two shift maps into a $(t+1)$-dimensional socle. No nonzero top vector becomes a socle vector: its corresponding linear combination of the two shift maps is injective on a nonzero space. Dividing the bottom by the new annihilator identifies these maps with multiplication by $z,w$ on $E_{t-1}$. We obtain (iii) when $a\ne b$, and (iv) when $a=b$.

For the general case, let $h>2$ be the least integer with $\J^hP=0$ and put $Z=\operatorname{ann}_{\J^{h-2}}P$. Then $P/Z$ has radical height two. An effective critical quotient of $P/Z$ is also one of $P$. Otherwise the preceding argument gives a radical morphism $\rho:a\to b$ acting with rank one on $P/Z$, annihilated there on both sides by the radical. Its image in $P(b)$ is not contained in $Z(b)$, so there is $\sigma\in\J^{h-2}(b,c)$ with $P(\sigma\rho)\ne0$. Since $\sigma$ kills $Z(b)$, this action has rank at most one. Furthermore $\rho\J P$ lies in $Z$, while $\J\sigma\rho\subseteq\J^h$. Hence $\mu=\sigma\rho$ has the required rank and annihilation properties.
\end{proof}

\subsection{Semisimplification}
The top functor is
\[
 (V,f,B)\longmapsto(V,\overline f,\overline B),\qquad
 (a,b)\longmapsto(a,\overline b),
\]
where $\overline f$ is the composite $V\xrightarrow{f}P(B)\to(P/\J P)(B)$ and bars on bottom objects and morphisms refer to $\A/\J$. A bond all of whose members contain $\J P$ is detected by this functor.

\begin{proposition}\label{prop:semisimplify}
For a coefficient module $P$, at least one of the following assertions holds:
\begin{enumerate}[label=\textnormal{(\alph*)},leftmargin=*]
\item $\Sspace(P;\mathcal K)$ contains a finitely controlled affine plane for every finite proper bond $\mathcal K$.
\item There is a finite proper bond $\mathcal K$, with $\J P\subseteq K$ for every $K\in\mathcal K$, such that the top functor
\[
 \Sspace(P;\mathcal K)\longrightarrow
 \Sspace_{\A/\J}(P/\J P;\mathcal K/\J P)
\]
is full, essentially surjective and reflects isomorphisms.
\end{enumerate}
The same properties in \textnormal{(b)} persist after adjoining any finite collection of proper subfunctors containing $\J P$ to the bond.
\end{proposition}
\begin{proof}
We induct on the length of $P$. If $P$ is semisimple, take the empty bond. All bottom morphisms modulo $\J$ lift, and the structure equation is unchanged because $\J P=0$. An invertible bottom map modulo the nilpotent ideal lifts to an invertible map, proving the assertion.

If $P$ has an effective critical quotient, Proposition~\ref{prop:critical}, Lemma~\ref{lem:bottom} and Proposition~\ref{prop:quotient} give (a) for every proper bond. Otherwise take $\mu:a\to b$ as in Lemma~\ref{lem:rank-one} and let $I$ be the bottom ideal it generates. Put
\[
 T=IP,\qquad D=\operatorname{ann}_I P.
\]
The two-sided radical annihilation implies that $T$ is simple at $b$, $P/D$ is simple at $a$, and
\[
 T\subseteq\J P\subseteq D,\qquad I^2P=0.
\]
For any bottom objects $B,B'$, the map
\begin{equation}\label{eq:rank-one-correction}
 I(B,B')\longrightarrow
 \Hom_k((P/D)(B),T(B'))
\end{equation}
is surjective. Indeed, on the copies of $a$ in $B$ and $b$ in $B'$, independent scalar multiples of $\mu$ realize all entries of a matrix between the corresponding one-dimensional stalks.

Consider the coefficient quotient $\bar P=P/T$ over $\bar\A=\A/I$. On objects avoiding $D$, the reduction to $\bar P$ is full. To see this, let $(\alpha,\bar\beta)$ be a morphism between their reductions and lift $\bar\beta$ to $\beta$. The error $f'\alpha-P(\beta)f$ has values in $T(B')$. Since avoidance of $D$ says that $V\to(P/D)(B)$ is injective, this error extends to a linear map $(P/D)(B)\to T(B')$. Correct $\beta$ by an element of $I(B,B')$ using \eqref{eq:rank-one-correction}. This gives the desired morphism. Conversely, every reduced object avoiding $D/T$ lifts by any linear lift of its structure map, and that lift avoids $D$ because $T\subseteq D$. Finally $I\subseteq\J$, so invertibility of its bottom map is detected after reduction. The first-space map is unchanged. This proves essential surjectivity and reflection of isomorphisms as well.

Apply induction to $\bar P$. If it satisfies (a), any induced proper bond from $P$ has a controlled plane over $\A/I$. Since $I$ annihilates $P/T$, Lemma~\ref{lem:bottom} lifts it to the coefficient module $P/T$ over $\A$, and Proposition~\ref{prop:quotient} then yields (a) for $P$. Otherwise choose its semisimplifying bond. Enlarge it by $D/T$. This is permitted because $D/T$ contains the radical $\J P/T$ of $\bar P$: avoidance of this additional member is detected on the top, so restricting both sides of a full, essentially surjective, isomorphism-reflecting top functor retains all three properties. Pull the enlarged bond back to $P$. Its members are proper and contain $\J P$. The full reduction just proved followed by the inductive top functor is precisely the top functor for $P$, since
\[
 (P/T)/(\J P/T)=P/\J P,
 \qquad (\A/I)/\rad(\A/I)=\A/\J.
\]
This proves (b). The same top-detection argument proves the final assertion.
\end{proof}

Call $P\subseteq M$ allowed if $P$ is not contained in any member of $\LL$. Its trace bond $\{L\cap P:L\in\LL\}$ is then proper. The full inclusion of its avoidance category in $\Sspace(M;\LL)$ preserves all Hom spaces and controllers.

Suppose from now on that $\Sspace(M;\LL)$ has no finitely controlled affine plane. For any allowed $P$, the top $P/\J P$ has dimension at most two at every point, with dimension two at at most one point. Otherwise a quotient of type (i) or (ii), together with Proposition~\ref{prop:quotient}, produces such a plane. Also alternative (a) of Proposition~\ref{prop:semisimplify} is excluded by the proper trace bond. Thus every allowed $P$ has a semisimplifying bond as in (b).

We call an allowed $P$ a pencil if its top has dimension two at a point $d$. The other generating points have one-dimensional top; they will be called its ordinary generating points. For a generating point $s$, write
\[
 P_s=\ker\bigl(P\longrightarrow(\topf P)_s\bigr),
\]
where $(\topf P)_s$ is its simple-isotypic top component at $s$. Thus $P_s(s)=\J P(s)$ and $P_s$ equals $P$ at the other basic points. For an ordinary point this is maximal; $P_d$ has codimension two.

\begin{proposition}\label{prop:saturation}
Every pencil $P$ satisfies $P(s)=M(s)$ for all $s\in\gen P$. In particular, there are only finitely many pencils.
\end{proposition}
\begin{proof}
Restrict to the full category on $\gen P$. Its restriction has the same top as $P$ at the retained points. Indeed, express every value of $P$ at an omitted point by its generators at retained points; composing these generating morphisms with a radical morphism gives a radical morphism between retained points. This proves that the radical of the restricted module is the restriction of $\J P$. Similarly, a subfunctor not containing $P$ already fails to contain it at a generating point. Thus the restricted trace bond is proper and a controlled plane there would give one in the original problem.

If the stated equality fails, $M/P$ is nonzero on this finite spectrum. Replace $M$ by the inverse image of a simple subfunctor of $M/P$, so that $M/P$ is simple at a generating point $x$ of $P$. This replacement is a subfunctor inclusion and preserves the absence assumption. Quotient by $P_d\cap P_x$ (by $P_d$ if $x=d$). Keep the induced bond, and restrict to the remaining nonzero support. Proposition~\ref{prop:quotient} and full inclusion show that the resulting problem still has no controlled plane. We have reduced to a semisimple $P$ with value $k^2$ at $d$ and, when $x\ne d$, value $k$ at $x$; the quotient $M/P$ is simple at $x$. Every surviving constraint still has proper trace on $P$.

First let $x\ne d$. Set $U=k^3$, $B=d^4\oplus x^3$, and take
\[
 c=(U,g,B),\qquad
 g_d=(a_3,b_3),\quad g_x=I_3
\]
as a $P$-space. It avoids every proper subfunctor of $P$: a deficiency at $d$ is detected by an injective combination of the two shifts, while a deficiency at $x$ is detected by $I_3$. Modulo the bottom radical, its endomorphism equations are those of $L_3$ together with the identity at $x$. Lemma~\ref{lem:shift} gives one common scalar on the first space and on both bottom multiplicity spaces. The kernel consists of maps with first component zero and radical bottom component, and is nilpotent. Thus $c$ is indecomposable, and every radical endomorphism of $c$ has radical bottom component.

Put $z=\Z(x)$. Every morphism $c\to z$ also has radical bottom component: its scalar row on the $x^3$ summand must vanish, by composing with the identity component of $g$. Apply the submodule algorithm of Proposition~\ref{prop:submodule} to $P\subseteq M$, and restrict its coefficient category to $\add(c\oplus z)$. The new coefficient module is
\[
 \widehat M(V,h,D)=M(D)/h(V).
\]
It has a subfunctor $Q$ defined by
\[
 Q(c)=M(B)/g(U),\qquad Q(z)=P(x).
\]
For the only nontrivial inclusion to check, a morphism $c\to z$ has radical bottom and hence acts as zero on the simple coefficient quotient $M/P$; it therefore maps $Q(c)$ into $P(x)$. Morphisms out of $z$ preserve the values of $P$.

The quotient map
\[
 Q(c)\longrightarrow (M/P)(B)=k^3
\]
kills the images in $Q(c)$ of all radical morphisms of $\add(c\oplus z)$. Radical endomorphisms of $c$ have radical bottom, which kills $M/P$, and morphisms from $z$ carry $Q(z)=P(x)$ into $P(B)/g(U)$. Consequently the top of $Q$ at $c$ has dimension at least three.

The induced bond has proper trace on $Q$. Its new member induced by $P$ is already proper at $c$. For an old member $L$, if $L(x)$ does not contain $P(x)$, the point $z$ witnesses properness. Otherwise $L(d)$ does not contain $P(d)=M(d)$, so the $d^4$ summand contributes codimension at least four to $L(B)\subset M(B)$. Adding the three-dimensional space $g(U)$ cannot fill this deficiency. Thus $Q(c)$ is not contained in $(L(B)+g(U))/g(U)$. A three-dimensional simple-isotypic quotient of $Q$ now gives a controlled plane by Proposition~\ref{prop:critical} and Proposition~\ref{prop:quotient}. Lifting it through the submodule algorithm contradicts the absence assumption.

If $x=d$, use $U=k^2$, $B=d^3$ and $g=(a_2,b_2)$. The corresponding object $c$ is indecomposable by the same endomorphism calculation. The top of $\widehat M$ on $\add c$ maps onto $(M/P)(d^3)=k^3$. Every old constraint, and also $P$, has codimension at least three on $d^3$, whereas $g(U)$ has dimension two. All their induced values are proper. The same three-dimensional quotient gives a contradiction.

Finally a pencil is generated by its values at its generating points, and each of those values equals the corresponding value of $M$. Its set of generating points therefore determines it uniquely. There are only finitely many subsets of the basic spectrum.
\end{proof}

\begin{lemma}\label{lem:ordinary-trace}
Let $P$ be a pencil and $s$ an ordinary generating point. Then $P_s=L\cap P$ for some $L\in\LL$. Hence every allowed $Q\subseteq P$ has nonzero image in $P(s)/\J P(s)$ at every ordinary generating point.
\end{lemma}
\begin{proof}
Suppose no trace equals $P_s$. Since $P_s$ is maximal, no proper trace contains it. Quotient $P$ by $P_s\cap P_d$ and retain the induced bond. The quotient is semisimple, of dimension two at $d$ and one at $s$, and no surviving constraint contains the image of $P_s$. Pass to its faithful semisimple bottom category.

There is a fully faithful affine plane with first space $W^3$, bottom $(W^4\tensor d)\oplus(W\tensor s)$, two components $I_W\otimes a_3,I_W\otimes b_3$ at $d$, and the row $(I,X,Y)$ at $s$. The shift equations make the first-space map three equal copies of $h$ and the $d$-map four equal copies. The identity in the ordinary row then identifies its bottom map with $h$, and the other two entries give $hX=X'h$, $hY=Y'h$.

A proper constraint whose value at $d$ is full would have value zero at $s$, and would therefore be the forbidden image of $P_s$. Every actual constraint is deficient at $d$; a nonzero linear combination of its two shift maps is injective, proving avoidance for all inputs. Thus the plane lies in the required avoidance category. Lemma~\ref{lem:bottom} and Proposition~\ref{prop:quotient} lift it to $P$, and full inclusion gives a controlled plane in the original problem, a contradiction. The final assertion follows because a subfunctor contained in $P_s=L\cap P$ is contained in $L$ and is not allowed.
\end{proof}

\begin{lemma}\label{lem:good-lines}
Let $P$ be a pencil with double point $d$. There is a finite nonempty set of lines $\mathcal E\subset\mathbb P((\topf P)(d))$ with the following property. Choose a line $\ell\notin\mathcal E$, a lift of any nonzero vector on $\ell$, and an arbitrary lift of a nonzero top vector at each ordinary generating point. These vectors generate the maximal subfunctor of $P$ whose top is $\ell$ at $d$ and is full at every ordinary point.
\end{lemma}
\begin{proof}
Take a semisimplifying bond for $P$ from Proposition~\ref{prop:semisimplify}, and enlarge each of its members to a maximal subfunctor. Fullness and reflection of isomorphisms persist because every added condition contains $\J P$ and is detected on the top. The maximal members at $d$ specify finitely many forbidden lines. Include one arbitrary additional line if necessary, so that their union $\mathcal E$ is nonempty.

Let $B$ be the sum of one copy of each generating point, and let $e\in P(B)$ be the tuple of chosen vectors. The object $(k,e,B)$ avoids the enlarged bond. At a forbidden double-point line its $d$-component does not lie on that line; a forbidden ordinary-point component is avoided by the chosen nonzero top vector.

For any basic point $y$ and $w\in\J P(y)$, the two objects with columns $e\oplus0$ and $e\oplus w$ on $B\oplus y$ also avoid that bond and have the same top image. Lift the identity between their top images by fullness. The lifted first-space map is the identity, and its bottom map is the identity modulo $\J$. In particular its component from the original $B$ to the last copy of $y$ is radical. The morphism equation at that copy says that $w$ is a sum of radical images of the chosen vectors. Hence they generate all of $\J P$.

Their images in the top generate exactly the selected line at $d$ and the full one-dimensional components at the ordinary points. Containing $\J P$, their generated subfunctor is therefore exactly the inverse image of this top hyperplane, which is maximal.
\end{proof}

\begin{proposition}\label{prop:allowed}
If $\Sspace(M;\LL)$ has no finitely controlled affine plane, the allowed subfunctors of $M$ form a constructible set of dimension at most one in a finite disjoint union of products of Grassmannians. More precisely, they consist of finitely many points and subsets of the families of maximal subfunctors of finitely many pencils.
\end{proposition}
\begin{proof}
If a member of $\LL$ equals $M$, there are no allowed subfunctors. Otherwise $M$ is allowed. Allowedness is upward closed among the subfunctors of $M$.

First suppose there are no pencils. Every allowed subfunctor has top multiplicity at most one at each basic point. It therefore has finitely many maximal proper subfunctors, one for each nonzero top component. Every allowed proper subfunctor is contained in an allowed maximal proper subfunctor. Starting at $M$, descend through these maximal subfunctors. The number of choices at each node is finite and the length decreases at each step; hence only finitely many allowed subfunctors occur.

In general there are finitely many pencils by Proposition~\ref{prop:saturation}. Choose one, $P$, minimal under inclusion. Every allowed proper subfunctor of $P$ has top multiplicity at most one at every point, by minimality. By Lemma~\ref{lem:ordinary-trace} it retains a nonzero top direction at every ordinary generating point of $P$.

Choose the exceptional lines $\mathcal E$ of Lemma~\ref{lem:good-lines}, and let $P^\ell$ be the corresponding maximal inverse images. An allowed proper subfunctor $Q\subsetneq P$ which is not maximal must be contained in one of the finitely many $P^\ell$ with $\ell\in\mathcal E$. Indeed, if it were contained in none of them, choose a vector in $Q(d)$ whose top lies outside all the exceptional lines, and choose the required ordinary top vectors inside $Q$. Such a vector exists because $k$ is infinite; the nonempty exceptional set also excludes the possibility of zero top image at $d$. Lemma~\ref{lem:good-lines} then puts a maximal subfunctor of $P$ inside $Q$, a contradiction.

Below each exceptional $P^\ell$ there are only finitely many allowed subfunctors. If any such subfunctor exists, $P^\ell$ itself is allowed by upward closure. No allowed subfunctor strictly below $P$ is a pencil, so the finite-branching argument of the first paragraph applies. Apart from these finite sets, the allowed subfunctors contained in $P$ are $P$ itself and maximal subfunctors of $P$. The latter are parametrized by the projective line of hyperplanes at $d$, together with finitely many ordinary-point choices.

Now adjoin $P$ to $\LL$. The new allowed subfunctors are exactly the former ones not contained in $P$. The new avoidance category is a full subcategory of the old one, so it still has no finitely controlled affine plane. Its pencils are among the previous pencils, and $P$ has been removed. Induction on their number proves the claimed description.

For constructibility, choose the stalk dimensions of a subfunctor; there are finitely many choices. Subfunctors with those dimensions are points of a product of Grassmannians satisfying the closed conditions
\[
 M(b)U_s\subseteq U_t
\]
for a finite basis of each $\Hom_\A(s,t)$. Not being contained in a fixed $L$ is an open condition on this subfunctor variety. The allowed locus is thus constructible. Each family of maximal subfunctors of a pencil is the inverse-image family of top hyperplanes, parametrized algebraically by $\mathbb P^1$ and finitely many points. The preceding description gives its dimension bound.
\end{proof}

\begin{lemma}\label{lem:inner-finite}
Assume $\Sspace(M;\LL)$ has no finitely controlled affine plane. Let $N\subseteq M$ be allowed, and fix a bottom object $B$ and an integer $t\ge0$. There are only finitely many isomorphism classes of $N$-spaces $(k^t,g,B)$ which avoid every proper subfunctor of $N$.
\end{lemma}
\begin{proof}
For $N=0$ there is only the map $g=0$. Suppose $N\ne0$. These objects avoid the finite semisimplifying bond furnished by Proposition~\ref{prop:semisimplify}. The top functor is full and reflects isomorphisms, so distinct isomorphism classes remain distinct after taking the top.

Write $B=\bigoplus_s s^{m_s}$. At an ordinary generating point of $N$, the top structure is a map $k^t\to k^{m_s}$. It is injective, since the original object avoids the inverse image of the top subfunctor which is zero at that point. If there is a double point $d$, the two top maps
\[
 a,b:k^t\longrightarrow k^{m_d}
\]
have every nonzero linear combination injective, since every top hyperplane has a proper inverse image in $N$. Lemma~\ref{lem:shift} gives only finitely many possibilities for this pair in the fixed dimensions.

Each ordinary-point injection can be put in standard form independently by its bottom general linear group. Any first-space change used to normalize the pair at $d$ can be absorbed by these bottom changes at all ordinary points. The remaining bottom summands, at points outside the top support, have zero structure map and fixed multiplicities. Thus the top objects have finitely many isomorphism classes. When there is no double point, the independent injections give the same conclusion directly. Lifting an isomorphism of top objects and using reflection of isomorphisms proves the assertion for the original objects.
\end{proof}

\section{Orbit parameters of subspace problems}

\subsection{Two dimension inequalities}
All constructible sets in this section are of finite type over $k$, with the dimension of their Zariski closure. Let an algebraic group $G$ act on a stable constructible set $X$. Write
\[
 X_j=\{x\in X:\dim Gx=j\},\qquad
 \Cmod_G(X)=\max_{X_j\ne\varnothing}(\dim X_j-j).
\]
The sets $X_j$ are constructible, by the fibre-dimension theorem applied to stabilizers. Empty strata are omitted. A stable constructible subset has no larger modality, and a finite union has modality the maximum of the modalities of its members. These assertions follow by intersecting with each $X_j$ and using the corresponding properties of dimension. We use the term modality only for this numerical invariant.

\begin{lemma}\label{lem:modality-fibre}
For an equivariant morphism of stable constructible sets $p:X\to T$,
\begin{equation}\label{eq:modality-fibre}
 \Cmod_G(X)\le\Cmod_G(T)+
 \sup_{t\in p(X)}\Cmod_{G_t}\bigl(p^{-1}(t)\bigr).
\end{equation}
The same statement holds for equivariant piecewise regular maps.
\end{lemma}
\begin{proof}
Stratify $X$ by $j=\dim Gx$ and $i=\dim Gp(x)$. In the fibre over $t=p(x)$, the orbit of $x$ under $G_t$ has dimension $j-i$: indeed $G_x\subseteq G_t$ and subtraction of the two orbit-dimension formulas gives this equality. If the supremum in \eqref{eq:modality-fibre} is $b$, a fibre of the $(i,j)$-stratum has dimension at most $b+j-i$. Its image has dimension at most $\dim T_i\le\Cmod_G(T)+i$. The fibre-dimension inequality bounds the stratum by $\Cmod_G(T)+b+j$. Subtract $j$ and take the finite maximum. For a piecewise regular map the same argument uses its constructible graph and the two projections.
\end{proof}

\begin{lemma}\label{lem:modality-image}
Let $H$ act on a constructible set $Y$, and let $\phi:Y\to X$ be a piecewise regular map taking each $H$-orbit into one $G$-orbit. Then $G\phi(Y)$ is constructible and
\begin{equation}\label{eq:modality-image}
 \Cmod_G(G\phi(Y))\le\Cmod_H(Y).
\end{equation}
If $\phi(y)$ and $\phi(y')$ lie in the same $G$-orbit exactly when $y$ and $y'$ lie in the same $H$-orbit, equality holds.
\end{lemma}
\begin{proof}
Partition $Y$ into its constructible subsets $Y_{ij}$ where $\dim Hy=i$ and $\dim G\phi(y)=j$. These subsets are $H$-stable. Consider the constructible map
\[
 G\times Y_{ij}\longrightarrow G\phi(Y_{ij}),\qquad (g,y)\longmapsto g\phi(y).
\]
Fix a point of its image and one preimage $(g,y)$. Projection of its fibre to $Y_{ij}$ contains $Hy$. Above each point of that orbit, the possible first components form a coset of a stabilizer of dimension $\dim G-j$. Every fibre therefore has dimension at least $i+\dim G-j$. It follows that
\[
 \dim G\phi(Y_{ij})-j\le\dim Y_{ij}-i.
\]
The images are constructible by Chevalley's theorem, which also applies to the graph of a piecewise regular map. Taking maxima proves the inequality. Under orbit reflection, the projection of every fibre is precisely one $H$-orbit. All the displayed fibre dimensions are then equalities, which gives the last assertion.
\end{proof}

These arguments use dimensions of varieties and constructible fibres. They apply to inseparable orbit maps as well. If an action factors through a surjective homomorphism of algebraic groups, its orbits, their dimensions, and its modality are unchanged.

\subsection{Induction on the first-space dimension}
\begin{theorem}\label{thm:subspace-bound}
Let $\A$ have finite basic spectrum, let $M$ be a pointwise finite coefficient module, and let $\LL$ be a finite bond. Suppose $\Sspace(M;\LL)$ has no finitely controlled affine plane. For every bottom object $B$ and integer $r\ge0$, put
\[
 X_{r,B}=\{f\in\Hom_k(k^r,M(B)):f^{-1}L(B)=0\ (L\in\LL)\}.
\]
For the change-of-basis action of $G=\GL_r\times\Aut_\A(B)$,
\begin{equation}\label{eq:subspace-bound}
 \Cmod_G(X_{r,B})\le r.
\end{equation}
\end{theorem}
\begin{proof}
We induct on $r$, simultaneously for all finite-spectrum coefficient categories, modules, bonds and bottoms. For $r=0$, $X_{r,B}$ is one point. Empty parameter spaces can be omitted, so assume $r>0$ and $X_{r,B}\ne\varnothing$.

Say that a subfunctor $N\subseteq M$ is met by $f$ if $f^{-1}N(B)\ne0$. Every $f$ meets $M$. Finite length ensures that some met subfunctor is minimal under inclusion. Such $N$ is allowed: if $N\subseteq L$ for $L\in\LL$, meeting $N$ would violate avoidance. If $f$ has a kernel, $N=0$ is permitted; it is possible only when the original bond is empty.

Let $\mathcal N$ be the constructible parameter set of allowed subfunctors from Proposition~\ref{prop:allowed}. Its dimension is at most one. In the finite disjoint union of products of Grassmannians for the possible dimension vectors of $N$, form
\[
 I=\{(f,N):f\in X_{r,B},\ N\text{ is a minimal subfunctor met by }f\}.
\]
This is constructible. Explicitly, subfunctors are given by the inclusions $M(b)N(s)\subseteq N(t)$ for a finite collection of basis morphisms $b:s\to t$. Meeting $N$ is the rank condition on $k^r\to M(B)/N(B)$. Nonminimality is the image of the incidence set with a strict flag $N'\subsetneq N$ and $f^{-1}N'(B)\ne0$. There are only finitely many possible pairs of dimension vectors for that flag; Chevalley's theorem gives constructibility of this image and of its complement in the meeting locus. The value
\[
 t=\dim f^{-1}N(B)
\]
is likewise a constructible rank condition.

Each bottom automorphism preserves $N(B)$, since $N$ is a subfunctor and the same holds for the inverse automorphism. Thus $G$ acts trivially on $\mathcal N$, and acts on $I$ through its action on $f$. The projection $I\to X_{r,B}$ is surjective and equivariant. By Lemma~\ref{lem:modality-image},
\[
 \Cmod_G(X_{r,B})\le\Cmod_G(I).
\]
It suffices to bound each fibre $I_N$ over $\mathcal N$ by $r-1$.

Fix $N$ and $1\le t\le r$. Put $U=f^{-1}N(B)$ and $g=f|_U$. Minimality says that $(U,g,B)$ avoids every proper subfunctor of $N$. By Lemma~\ref{lem:inner-finite}, for fixed $N,t,B$ there are only finitely many isomorphism classes of these inner objects. This also covers $N=0$, where $g=0$.

Choose one representative $C=(k^t,g,B)$. Apply the submodule algorithm of Proposition~\ref{prop:submodule} to $N\subseteq M$, and restrict its new coefficient category to $\add C$. This category has finite basic spectrum, by Krull--Schmidt. Its coefficient value at $C$ is
\[
 \widehat M(C)=M(B)/g(k^t).
\]
It has no finitely controlled affine plane: a plane and its controller would remain such under the full inclusion into the whole lower coefficient category, and Proposition~\ref{prop:submodule} would lift it to the original problem.

Let $Y_C$ be the open set of lower maps
\[
 q:k^{r-t}\longrightarrow M(B)/g(k^t)
\]
avoiding the induced bond, and let $H_C=\GL_{r-t}\times\Aut(C)$. By induction,
\[
 \Cmod_{H_C}(Y_C)\le r-t.
\]
Choose a linear section $\ell:M(B)/g(k^t)\to M(B)$ and define
\[
 \phi_C(q)=[\,g\ \ \ell q\,]:k^t\oplus k^{r-t}\longrightarrow M(B).
\]
The submodule algorithm shows that this map has values in $X_{r,B}$ and sends each $H_C$-orbit into a $G$-orbit. It is linear in $q$. Every original $f$ having inner object isomorphic to $C$ lies in $G\phi_C(Y_C)$: first choose a basis of $U$ and a bottom isomorphism realizing $C$, then choose a complement to $U$. The difference between the outside columns and $\ell q$ lies in $g(k^t)$ and is removed by an upper triangular change of the first-space basis.

By Lemma~\ref{lem:modality-image}, each such saturation has modality at most $r-t$. Intersecting it with the stable constructible locus $I_N$ cannot increase this bound. There are only finitely many choices of $t$ and of $C$, so
\[
 \Cmod_G(I_N)\le\max_{1\le t\le r}(r-t)\le r-1.
\]
Representatives and sections have been chosen only for the fixed fibre $N$. The global set $I$ was defined before these choices. Finally Lemma~\ref{lem:modality-fibre}, applied to $I\to\mathcal N$ with trivial base action, gives
\[
 \Cmod_G(I)\le\dim\mathcal N+(r-1)\le r.
\]
This completes the induction.
\end{proof}

\section{Finite-dimensional algebras}

\subsection{A socle element and its extension problem}
Let $A$ be a basic finite-dimensional algebra with primitive idempotents $e_1,\ldots,e_q$ and radical $J_A$. Fix
\begin{equation}\label{eq:socle-element}
 0\ne\sigma\in e_tJ_Ae_s,\qquad J_A\sigma=\sigma J_A=0,
 \qquad A_0=A/(k\sigma).
\end{equation}
Every $a\in A$ has the form $a=\sum_i\lambda_i e_i+r$ with $r\in J_A$. Equation~\eqref{eq:socle-element} gives $a\sigma=\lambda_t\sigma$ and $\sigma a=\lambda_s\sigma$, so the line $k\sigma$ is a two-sided ideal. For an $A$-module $Y$, write $Y_i=e_iY$. Its largest $A_0$-submodule $Z$ is given by
\begin{equation}\label{eq:ann-sigma}
 Z_s=\ker\bigl(\sigma:Y_s\to Y_t\bigr),\qquad Z_i=Y_i\quad(i\ne s).
\end{equation}
To check that this is a submodule, only radical maps into the $s$-component need consideration; their composites with $\sigma$ vanish by \eqref{eq:socle-element}. The same equation shows that the quotient is $S_s\tensor V$, where $S_s$ is the simple at $s$ and $\dim V=\rk Y(\sigma)$. If $s=t$, then $\sigma^2=0$, so its image is still contained in $Z_s$.

On $\modu A_0$ define coefficient functors
\begin{equation}\label{eq:extension-coeff}
 M(Z)=\Ext^1_A(S_s,Z),\qquad
 N(Z)=\Ext^1_{A_0}(S_s,Z)\subseteq M(Z).
\end{equation}
The inclusion is injective: an equivalence between two extensions whose middle terms are $A_0$-modules is already an $A_0$-module map. These are covariant additive functors with finite-dimensional values.

\begin{lemma}\label{lem:extension-evaluation}
There is a natural linear map $\delta_Z:M(Z)\to Z_t$ with kernel $N(Z)$. An extension with class $f:V\to M(Z)$ has $Z$ as its largest $A_0$-submodule exactly when $\delta_Z f$ is injective, or equivalently when $f^{-1}N(Z)=0$.
\end{lemma}
\begin{proof}
In an extension $0\to Z\to Y\to S_s\to0$, choose a lift $v\in Y_s$ of the standard generator of $S_s$. Set $\delta_Z([Y])=\sigma v$. This lies in $Z_t$ and is independent of the lift, since $\sigma Z=0$. Equivalences of extensions preserve it, and pushout along $b:Z\to Z'$ sends it to $b_t(\sigma v)$.

Linearity can also be seen from a projective presentation. Put $P_s=Ae_s$ and $\Omega_s=J_Ae_s$. A class in $\Ext^1_A(S_s,Z)$ is represented by an $A$-map $\varphi:\Omega_s\to Z$, modulo maps extending to $P_s$. The pushout is
\[
 Y_\varphi=(Z\oplus P_s)/\{(\varphi(w),-w):w\in\Omega_s\},
\]
and evaluation is $\varphi\mapsto\varphi(\sigma)$. A map $P_s\to Z$ vanishes at $\sigma$, because $\sigma Z=0$. Thus evaluation descends linearly to $\Ext^1$. Its kernel consists exactly of extensions with middle term annihilated by $\sigma$, hence of the extensions in $\modu A_0$.

Tensor the projective presentation of $S_s$ with $V$. Since $\Hom_k(V,-)$ is exact, its Hom quotient identifies $\Ext^1_A(S_s\tensor V,Z)$ with $\Hom_k(V,M(Z))$. For a quotient $S_s\tensor V$, the induced $\sigma$-map on the quotient multiplicity space is $\delta_Zf:V\to Z_t$. Its kernel measures the additional vectors annihilated by $\sigma$ beyond $Z$. This proves the final assertion.
\end{proof}

Let $E$ assign to $Y$ its extension data $(V,f,Z)$, using \eqref{eq:ann-sigma}; quotient multiplicity spaces can be taken canonically as $e_s(Y/Z)$. Then
\begin{equation}\label{eq:extension-functor}
 E:\modu A\longrightarrow\Sspace(M;\{N\})
\end{equation}
is additive, full, essentially surjective, reflects isomorphisms, and sends no nonzero object to zero. Here the bottom category is $\modu A_0$.

For completeness, the morphism assertion is the elementary extension criterion. Given $(a,b):(V,f,Z)\to(V',f',Z')$, the equation $M(b)f=f'a$ says that pushout and pullback extension classes agree. Choose projective representatives $\varphi:\Omega_s\tensor V\to Z$ and $\varphi':\Omega_s\tensor V'\to Z'$. The difference
\[
 b\varphi-\varphi'(1\otimes a)
\]
extends to a map $\psi:P_s\tensor V\to Z'$. The formula
\[
 [z,p]\longmapsto[bz+\psi(p),(1\otimes a)p]
\]
defines a map of the pushout middle terms inducing $b$ and $a$. It is well defined because it takes $(\varphi(w),-w)$ into a target relation. This proves fullness. Essential surjectivity follows from the same pushout construction and Lemma~\ref{lem:extension-evaluation}. If both endpoints are isomorphisms, the middle map is an isomorphism by injectivity and surjectivity in the two short exact sequences. Finally, a map killed by $E$ has both endpoint maps zero and factors as
\begin{equation}\label{eq:extension-kernel}
 Y\longrightarrow S_s\tensor V\longrightarrow Z'\longrightarrow Y'.
\end{equation}
In particular its factorization uses only copies of $S_s$.

\begin{proposition}\label{prop:extension-lift}
If the avoidance problem in \eqref{eq:extension-functor}, or its restriction to a full additive bottom subcategory, has a finitely controlled affine plane, then $A$ is finitely controlled wild.
\end{proposition}
\begin{proof}
Write the plane's bottom template as $Z_0$ and its first-space template as $V_0$. Lift its three maps $f_i:V_0\to\Ext^1_A(S_s,Z_0)$ to maps
\[
 \varphi_i:\Omega_s\tensor V_0\longrightarrow Z_0\qquad(0\le i\le2).
\]
For $(W,X,Y)$, use the representative
\[
 I_W\otimes\varphi_0+X\otimes\varphi_1+Y\otimes\varphi_2
\]
with the tensor factors reordered in the indicated way. In the vector-space splitting supplied by $P_s=ke_s\oplus\Omega_s$, its middle module has underlying space
\[
 (W\tensor Z_0)\oplus(S_s\tensor W\tensor V_0).
\]
Each idempotent acts by a fixed diagonal block. A radical element acts on the old submodule by its fixed action and from the quotient by the corresponding value of the displayed representative. Its matrices are consequently constant plus terms linear in $X,Y$. An intertwiner acts by its repeated tensor copies on both summands. Thus the lift $F$ is a faithful exact functor, and $EF$ is the prescribed plane.

The functor $E$ reflects isomorphisms and kills no nonzero object. A decomposition of $F(W)$ would therefore give a decomposition of its indecomposable plane image whenever $W$ is indecomposable. Also an isomorphism of $F$-images yields an isomorphism of plane images. Hence $F$ is a representation embedding.

Let $D$ control the plane, and choose an extension object $\widehat D$ with $E(\widehat D)\simeq D$. Compose $E$ on image Hom spaces with the plane's multiplicative retraction. If a morphism has zero retraction, its $E$-image factors through copies of $D$. Fullness lifts the two legs through copies of $\widehat D$. The difference from the original morphism is killed by $E$, and factors through copies of $S_s$ by \eqref{eq:extension-kernel}. Thus the retraction kernel is contained in $[\widehat D\oplus S_s]$. Lemma~\ref{lem:rank-cut}, after the fully faithful source change $J$, makes this an exact control ideal. This gives the required finite controller.
\end{proof}

\subsection{A linear parameter bound}
For a basic algebra $A$ and dimension vector $\mathbf d=(d_i)$, write $\Rep_A(\mathbf d)$ for the affine variety of module structures on $\bigoplus_i k^{d_i}$ with the idempotents fixed as coordinate projections. Its group is $G_{\mathbf d}=\prod_i\GL_{d_i}$.

\begin{theorem}\label{thm:algebra-bound}
If a basic finite-dimensional algebra $A$ is not finitely controlled wild, then, for every $\mathbf d$,
\begin{equation}\label{eq:algebra-bound}
 \Cmod_{G_{\mathbf d}}\bigl(\Rep_A(\mathbf d)\bigr)\le\sum_i d_i.
\end{equation}
The same bound $d$ holds for the $\GL_d$-action on the variety $\Rep_A(d)$ of all unital algebra maps $A\to\operatorname{Mat}_d(k)$.
\end{theorem}
\begin{proof}
Induct on $\dim_k A$. Every quotient of $A$ also lacks finite controlled wildness, since inflation is fully faithful and exact and preserves the same controller. For semisimple basic $A$, a fixed dimension vector has a single isomorphism class and modality zero.

Suppose $J_A\ne0$. Choose a highest nonzero power $J_A^l$, and a nonzero component $\sigma\in e_tJ_A^le_s$. Then \eqref{eq:socle-element} holds, and $A_0$ has smaller dimension. Fix $\mathbf d$, put $d=\sum_i d_i$, and stratify $\Rep_A(\mathbf d)$ by $r=\rk Y(\sigma)$. There are finitely many stable constructible strata.

On a nonempty rank stratum the kernel map at vertex $s$ is regular into $\operatorname{Gr}(d_s-r,k^{d_s})$. Indeed, on the open chart of a nonzero rank-$r$ minor, solving the pivot coordinates writes the kernel as a graph with entries polynomial divided by that minor. These charts cover the rank stratum. Its image is the entire Grassmannian, since it is equivariant and the change-of-basis group acts transitively there. Fix a kernel $K$, and let $P\subseteq G_{\mathbf d}$ be its stabilizer. Lemma~\ref{lem:modality-fibre} bounds the modality of the rank stratum by that of its fibre over $K$, under $P$; all such fibres are conjugate.

Choose a complement of $K$ at vertex $s$. Restriction to the fixed subspace $K\oplus\bigoplus_{i\ne s}k^{d_i}$ extracts fixed matrix blocks. It therefore gives a regular $P$-equivariant map from this fibre to
\[
 \Rep_{A_0}(\mathbf d-r\mathbf e_s).
\]
The action of $P$ on the old module factors onto the full old change-of-basis group: its block on $K$ and its blocks at the other vertices are arbitrary, independently of its quotient block. Thus induction bounds the modality of the base by $d-r$.

Fix one old module $Z$ in this base, and let $\chi_s:A\to k$ be the character of $S_s$. In the chosen vector-space splitting, all remaining action matrices have the form
\[
 \rho_c(a)=\begin{pmatrix}\rho_Z(a)&c(a)\\0&\chi_s(a)I_r\end{pmatrix}.
\]
Here $c:A\to\Hom_k(k^r,Z)$ is linear and satisfies
\begin{equation}\label{eq:extension-cocycles}
 c(e_i)=0,\qquad
 c(ab)=\rho_Z(a)c(b)+c(a)\chi_s(b).
\end{equation}
These are linear equations in $c$, so their solutions form a vector space $\mathcal Z^1(Z,r)$. A change of splitting by $u:k^r\to Z_s$ changes $c$ by a map in the image of
\[
 (d_Zu)(a)=\rho_Z(a)u-u\chi_s(a).
\]
The quotient is naturally
\begin{equation}\label{eq:cocycle-ext}
 \mathcal Z^1(Z,r)/\im d_Z
 \simeq\Hom_k(k^r,\Ext^1_A(S_s,Z)).
\end{equation}
To check this directly, send $c$ to the $A$-linear map
\[
 \varphi_c:J_Ae_s\tensor k^r\to Z,\qquad
 \varphi_c(w\otimes v)=c(w)v.
\]
Its $A$-linearity follows from \eqref{eq:extension-cocycles} and $\chi_s(w)=0$. Conversely, an $A$-linear $\varphi$ defines
\[
 c(a)v=\varphi\bigl((ae_s-\chi_s(a)e_s)\otimes v\bigr).
\]
The expression in parentheses belongs to $J_Ae_s$. The identity
\[
 ab e_s-\chi_s(ab)e_s
 =a(be_s-\chi_s(b)e_s)+\chi_s(b)(ae_s-\chi_s(a)e_s)
\]
proves the cocycle equation, and $e_ie_s=\chi_s(e_i)e_s$ proves the idempotent condition. These constructions are inverse. Under them, $d_Zu$ corresponds to the restriction of the $A$-map $P_s\tensor k^r\to Z$ sending $e_s\otimes v$ to $u(v)$. Thus the quotient is exactly the projective-presentation description of $\Ext^1$ in Lemma~\ref{lem:extension-evaluation}, proving \eqref{eq:cocycle-ext}.

The stabilizer $P_Z$ of $Z$ in $P$ consists of the matrices
\[
 g=\begin{pmatrix}b&t\\0&h\end{pmatrix},\qquad
 b\in\Aut_{A_0}(Z),\quad h\in\GL_r,\quad t:k^r\to Z_s.
\]
Conjugation sends $c$ to
\[
 c'(a)=\bigl(bc(a)+t\chi_s(a)-\rho_Z(a)t\bigr)h^{-1}.
\]
Consequently the induced action on \eqref{eq:cocycle-ext} is
$f\mapsto M(b)fh^{-1}$, and the subgroup with $b=1$, $h=1$ supplies exactly all coboundary translations. Since $\chi_s(\sigma)=0$ and $\sigma Z=0$, the remaining $\sigma$-map is $c(\sigma)=\delta_Z f$. Hence the rank condition selects exactly
\begin{equation}\label{eq:extension-fibre-locus}
 \{f:k^r\to M(Z):f^{-1}N(Z)=0\}.
\end{equation}
Choose a linear section of \eqref{eq:cocycle-ext}. It defines a regular map from \eqref{eq:extension-fibre-locus} into the fixed-$Z$ fibre. The conjugation formula shows that it takes every $\GL_r\times\Aut(Z)$-orbit into one $P_Z$-orbit, and that its $P_Z$-saturation is the whole fibre. Lemma~\ref{lem:modality-image} bounds the fibre modality by that of \eqref{eq:extension-fibre-locus} under $\GL_r\times\Aut(Z)$.

Restrict the coefficient category in \eqref{eq:extension-coeff} to $\add Z$. This has finite basic spectrum, and it has no finitely controlled plane by Proposition~\ref{prop:extension-lift}. Theorem~\ref{thm:subspace-bound} bounds the last modality by $r$. Applying Lemma~\ref{lem:modality-fibre} to the restriction map gives
\[
 (d-r)+r=d
\]
as the bound for each rank stratum, proving \eqref{eq:algebra-bound}. The case $r=0$ is included: the middle module is the old module and the extension first space is zero.

For the last assertion, stratify $\Rep_A(d)$ by the ranks $d_i$ of the primitive idempotents. Their images form an ordered direct-sum decomposition of $k^d$. The map to this decomposition is regular on the rank stratum by the same nonzero-minor charts. All decompositions of these dimensions comprise one $\GL_d$-orbit. The fibre over the standard decomposition is $\Rep_A(\mathbf d)$, with stabilizer $\prod_i\GL_{d_i}$. Another application of Lemma~\ref{lem:modality-fibre} gives the bound $d$ on each stratum. There are finitely many dimension vectors, so it holds on the whole variety.
\end{proof}

\subsection{Quadratic growth and the conclusion}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Finite controlled wildness is preserved by an exact equivalence of module categories: all Hom spaces and their compositions are identified, finite controllers are carried to finite controllers, and the definition of the radical is preserved. Replace $A$ by a basic Morita equivalent algebra $A^{\mathrm b}$.

Ordinary wildness supplies a representation embedding from $\fin R$ into $\modu A$; composing with the equivalence and with $J:\modu S\to\fin R$ gives an exact representation embedding $K:\modu S\to\modu A^{\mathrm b}$. By Lemma~\ref{lem:source-change}, the triples $(I,X,Y)$ with $X,Y\in\operatorname{Mat}_n(k)$ yield a polynomial family of $A^{\mathrm b}$-modules of dimension $cn$, with $c>0$ independent of $n$, and the family reflects simultaneous similarity.

Let $U_n$ be the open subset of $\operatorname{Mat}_n(k)^2$ consisting of pairs whose common centralizer is $kI$. It is open because the centralizer is the kernel of the linear system
\[
 HX-XH=0,\qquad HY-YH=0,
\]
whose coefficient matrix depends polynomially on $X,Y$. This kernel always contains $kI$, and equality is a maximal-rank condition. The set is nonempty: take $X$ diagonal with distinct diagonal entries and $Y$ with ones in all adjacent subdiagonal positions. A matrix commuting with $X$ is diagonal, and commuting with $Y$ makes all its entries equal. Thus $\dim U_n=2n^2$ and every $\GL_n$-orbit in $U_n$ has dimension $n^2-1$. Consequently
\[
 \Cmod_{\GL_n}(U_n)=n^2+1.
\]
The polynomial family above is orbit-compatible and reflects orbits. By the equality case of Lemma~\ref{lem:modality-image}, its $\GL_{cn}$-saturated image has modality $n^2+1$.

If $A^{\mathrm b}$ were not finitely controlled wild, Theorem~\ref{thm:algebra-bound} would bound the modality of this stable constructible subset of $\Rep_{A^{\mathrm b}}(cn)$ by $cn$. Choosing $n>c$ gives $n^2+1>cn$, a contradiction. Hence $A^{\mathrm b}$, and then $A$, has a finitely controlled exact representation embedding. Lemma~\ref{lem:source-change} gives its finite-free source-side bimodule form without changing the controller.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:universal}]
We use the generator encoding in \cite[Example~1]{Drozd2007}. Choose algebra generators $b_1,\ldots,b_m$ of $B$, adjoining zero generators if necessary so that $m\ge2$. For a finite-dimensional $B$-module $W$, let $B_i$ be the action of $b_i$. On $W^m$, take the first free operator to be $\operatorname{diag}(\lambda_1I,\ldots,\lambda_mI)$ with distinct scalars, and take the second operator to have diagonal blocks $B_i$, adjacent subdiagonal blocks $I$, and other blocks zero. As in \eqref{eq:amplifier}, every intertwiner consists of repeated copies of one map commuting with all $B_i$. This is exactly a $B$-module map. The construction is therefore fully faithful and exact. Composition with the embedding of Theorem~\ref{thm:main} preserves its Hom decomposition and the same controller $C$ for every $B$. The construction is given by the right-$B$-free bimodule $B^m$, so composition with the free source-side bimodule in that theorem has the same tensor form.
\end{proof}

\end{document}